\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\ifdefined\pdfgentounicode\pdfgentounicode=1\fi
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage{amsmath,amsthm,amssymb,mathtools,bm}
\usepackage{booktabs,array,longtable,tabularx,enumitem,graphicx,tikz,xcolor}
\usetikzlibrary{arrows.meta,calc,positioning}
\usepackage[letterpaper,textwidth=6.09in,textheight=8.86in,centering,headheight=15pt,headsep=17pt,footskip=30pt]{geometry}
\definecolor{mrink}{HTML}{173A48}
\definecolor{teal}{HTML}{087368}
\definecolor{rust}{HTML}{96381C}
\definecolor{accent}{HTML}{175A57}
\usepackage[pdfencoding=auto,unicode=true,colorlinks=true,linkcolor=mrink,citecolor=mrink,urlcolor=mrink,bookmarksnumbered=true]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}

\newtheorem{conjecture}[theorem]{Conjecture}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}

\DeclareMathOperator{\cl}{cl}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\Rep}{Rep}

\newcommand{\TT}{\mathcal{T}}

\newcommand{\QQ}{\mathbb Q}

\newcommand{\arref}[1]{\href{https://arxiv.org/abs/#1}{\texttt{arXiv:#1}}}
\newcommand{\doiref}[1]{\href{https://doi.org/#1}{\texttt{doi:#1}}}

\newcommand{\Ccyc}{\mathsf M}
\newcommand{\Ctri}{\mathcal A}
\newcommand{\Cprod}{\mathcal T}
\newcommand{\Cgrid}{\mathsf Q}
\newcommand{\Ccomplete}{\mathsf G}
\newcommand{\Cdepth}{\tau}
\newcommand{\Cdefect}{\epsilon}
\newcommand{\Ctw}{\operatorname{tw}}

\newcommand{\RU}{\mathcal U}
\newcommand{\Rdeg}{\boldsymbol{\alpha}}
\newcommand{\Rex}{\mathcal J}
\newcommand{\Rmat}{\mathcal H}
\newcommand{\Rgrid}{\mathcal R}
\newcommand{\Rfil}{\mathcal F}

\hypersetup{
  pdftitle={Treewidth thresholds for graphic tests of matroid representability},
  pdfauthor={Kevin Cui},
  pdfkeywords={matroid representability, division rings, field representability, tensor products, symmetric powers, graphic matroids, treewidth, grid minors, projective geometry, Pappus theorem},
  pdfsubject={Matroid theory},
  pdflang={en-US},
  pdfdisplaydoctitle=true
}

\makeatletter
\def\ps@paper{\let\@oddfoot\@empty\let\@evenfoot\@empty
\def\@oddhead{\vbox{\hbox to\textwidth{\color{mrink}\footnotesize\sffamily Treewidth thresholds for graphic tests\hfil Kevin Cui\qquad\thepage}\vskip 4pt\hrule height .35pt}}\let\@evenhead\@oddhead}
\makeatother

\title{Treewidth thresholds for graphic tests of matroid representability}
\author{Kevin Cui}
\date{31 December 2026}

\begin{document}
\pagestyle{paper}
\thispagestyle{plain}
\noindent{\small\sffamily\bfseries\color{accent} PREPRINT\hfill 31 December 2026}\par
\vskip 6pt\hrule height .55pt\vskip 20pt
\begin{center}
{\LARGE\bfseries\color{mrink}Treewidth thresholds for graphic tests\\of matroid representability\par}
\vspace{11pt}
{\large Kevin Cui\par}
\end{center}
\medskip
\begin{quote}\small
\noindent\textbf{Abstract.} Unrestricted graphic tensor tests for matroid representability over a division ring have exact treewidth threshold three on connected inputs, whereas requiring each product to admit a full-rank ordinary symmetric square drops the threshold to treewidth two and characterizes representability over a commutative field even for disconnected inputs. Start from a tetrahedron or a single edge and repeatedly attach a separate new triangle to every current edge. A finite connected matroid is representable over a division ring if and only if it admits a tensor product with the cycle matroid of every expanded tetrahedron; passing all tests of treewidth at most two is equivalent to having rank at most three or being skew-representable. By contrast, any finite matroid, possibly disconnected, is representable over a field if and only if at every round some product with the expanded edge admits an ordinary symmetric square, with no compatibility across depths. The proofs build rank-preserving intersection completions that preserve prescribed products, enforce Desargues incidences via a tetrahedron and Pappus incidences via a symmetric square, and use mixed terms of the square to synchronize component characteristics. We classify core graphs, characterize extendibility of prescribed width-two products, and show that certifying representation implications to targets of bounded rank requires treewidth linear in that bound. For simple coloopless matroids and cliques on at least five vertices, the worst-case grid side forcing a clique-product minor grows as clique size times the square root of the rank. Finally, splitting ordinary symmetric powers along flags of flats yields a single-extension field criterion with two attached triangles and a rank-gap theorem toward the single-triangle conjecture.

\end{quote}

\section{Introduction}\label{C:intro}

A representation of a matroid $M$ over a division ring produces a
tensor product of $M$ with the cycle matroid of every finite graph:
a signed incidence matrix has central entries, so taking its
Kronecker product with the representing matrix presents no
order-of-multiplication issue. When the representing ring is a
commutative field, multiplying linear forms supplies, in addition,
an ordinary full-rank symmetric square of every such product.
Call a matroid \emph{skew-representable} if it is representable over
some division ring, and \emph{field-representable} if it is
representable over some commutative field. How structurally simple
can a fixed family of test graphs be if the existence of graphic
tensor products alone is to characterize skew representability, and
how does this threshold change when each product is also required to
admit an ordinary symmetric square?

Our central result establishes an exact treewidth dichotomy between
these two tests. Unrestricted graphic tensor tests for division-ring
representability on connected inputs have exact treewidth threshold
three, whereas requiring each product to admit a full-rank ordinary
symmetric square drops the threshold to treewidth two and
characterizes field representability even for disconnected inputs.

The distinction between choosing a test graph and choosing a product
was highlighted by B\'erczi, Geh\'er, Imolay, Lov\'asz, Padr\'o and
Schwarcz \cite[Theorem~1.1, Remark~5.12 and Section~8, Question~2]{BGL},
who characterized skew representability of connected matroids by
arbitrarily long sequences of tensor products with a three-point
line, where intermediate matroids may depend on $M$. Fixed graphic
tests were established in \emph{Tensor products, symmetric squares,
and matroid representability} \cite[Theorem~A and Section~4]{Sprev}:
for connected inputs, complete graphs of all orders or square grids
of all side lengths test skew representability via products alone and
field representability via products admitting a symmetric square, with
independent choices at each graph. Complete graphs and square grids
have unbounded treewidth, raising two basic questions
\cite[Further questions]{Sprev}: whether bounded-treewidth test
families suffice, and whether the ground-set size dependence in the
square grid bound forcing a clique-product minor can be removed.
This paper resolves both questions sharply, determines the treewidth
cost of relative representation implications, and establishes a
complementary field criterion obtained by splitting ordinary
symmetric powers along flags of flats.

\paragraph{The treewidth-three skew threshold and the width-two field drop.}
For a finite graph $G$, write $\Ccyc(G)$ for its cycle matroid.
Form $\Ctri G$ by retaining every edge $uv$ of $G$ and adding a
separate fresh vertex $w_{uv}$ adjacent to $u$ and $v$, and set
$G^{[n]}=\Ctri^n G$ with $G^{[0]}=G$. At each round \emph{every}
present edge receives a new triangle. Write
\[
  N_n = \Ccyc(K_2^{[n]}), \qquad n\ge 0.
\]
A \emph{tensor product} of finite matroids $M,N$ is a matroid $P$ on
$E(M)\times E(N)$ satisfying the box-rank identity
\begin{equation}\label{C:box}
  r_P(X\times Y)=r_M(X)\,r_N(Y)
  \qquad (X\subseteq E(M),\ Y\subseteq E(N)).
\end{equation}
Write $\TT(M,N)$ for the set of these products, following
Las Vergnas~\cite{LV}, and say that $M$ \emph{passes} a graph $G$
if $\TT(M,\Ccyc(G))$ is nonempty. An \emph{ordinary symmetric square}
of $P$ is a matroid on the unordered pairs of elements of $P$ (with
repetition) of full rank $\binom{r(P)+1}{2}$ in which every nonloop
row $y\mapsto xy$ identifies $P$ with its image restriction and every
pair containing a loop is a loop. Representations over division rings
use columns in right vector spaces; fields are always commutative.

\begin{theorem}[The skew threshold]\label{C:main}
Let $M$ be a finite connected matroid.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $M$ passes $K_4^{[n]}$ for every $n\ge0$ if and only if $M$
is representable over a division ring.
\item The following three conditions are equivalent.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $M$ passes $K_2^{[n]}$ for every $n\ge0$.
\item $M$ passes every graph of treewidth at most two.
\item $r(M)\le3$ or $M$ is representable over a division ring.
\end{enumerate}
\item Every matroid passes every forest. The least uniform treewidth
bound for a family testing division-ring representability on connected
inputs is three.
\end{enumerate}
The products at different depths can be chosen independently.
\end{theorem}

Theorem~\ref{C:main} separates the two roles of $K_4^{[n]}$. Its
recursive triangle attachments complete missing intersections of
flats without increasing the rank of the input, forcing coordinates
over a division ring in rank at least four. Its fixed tetrahedron
core supplies the local Desargues obstruction in rank three (also
visible from the rank inequality of B\'erczi et al.\
\cite[Theorem~7.9]{BGL}), remaining available after every round of
completion. In contrast, modular amalgamation shows that
\emph{every} rank-three matroid---including every non-Desarguesian
plane---passes \emph{every} graph of treewidth at most two.
The graph $K_4^{[n]}$ has $6\cdot 3^n$ edges, $1+3^{n+1}$ vertices,
and treewidth three; the first failing depth on non-representable
inputs cannot be bounded computably in $|E(M)|$
(Corollary~\ref{C:nodepth}).

Imposing a single ordinary symmetric square on each product changes
both the treewidth threshold and the connectivity requirement.

\begin{theorem}[The width-two field test]\label{F:headline}
For any finite matroid $M$, including a disconnected one, the
following are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $M$ is representable over some commutative field.
\item For each $n\ge0$ there is a product $P_n\in\TT(M,N_n)$ admitting
an ordinary full-rank symmetric square.
\end{enumerate}
There is no compatibility requirement on either the products or
their squares, and it suffices to have witnesses for unbounded $n$.
In particular, one may use any family of graphs containing the
sequence $K_2^{[n]}$ as minors at unbounded depths.
\end{theorem}

Each $K_2^{[n]}$ ($n\ge 1$) is a $2$-tree and therefore has treewidth
two. The symmetric square forces every plane inside a fixed-rank
projective completion to satisfy Pappus' axiom---even allowing
arbitrary extra incidences among the nine configuration points---while
its mixed terms couple distinct connected components and synchronize
the characteristics of their representing fields via finite
characteristic records. At treewidth one (forests), the
square-constrained test reduces precisely to requiring both an
ordinary symmetric square of $M$ and $\TT(M,M)\ne\varnothing$
(Proposition~\ref{C:forestfield}), leaving open whether those two
conditions already force field representability.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=.85,line cap=round,line join=round]
\foreach \x in {0,4.5,9}{
 \draw[thick,mrink] (\x-1.35,0)--(\x+1.35,0);
}
\foreach \x in {4.5,9}{
 \begin{scope}[shift={(\x,0)}]
 \draw[thick,teal!75!black] (-1.35,0)--(0,1.65)--(1.35,0);
 \fill (0,1.65) circle(2pt);
 \end{scope}
}
\begin{scope}[shift={(9,0)}]
 \draw[thick,orange!85!black] (-1.35,0)--(0,-1.22)--(1.35,0)
 (-1.35,0)--(-1.6,1.55)--(0,1.65)--(1.6,1.55)--(1.35,0);
 \foreach \p in {(0,-1.22),(-1.6,1.55),(1.6,1.55)}\fill \p circle(2pt);
\end{scope}
\foreach \x/\i in {0/0,4.5/1,9/2}{
 \fill (\x-1.35,0) circle(2pt) (\x+1.35,0) circle(2pt);
 \node at (\x,-1.8) {$n=\i$};
}
\end{tikzpicture}
\caption{The first three edge expansions $K_2^{[n]}$ ($n=0,1,2$) used
in Theorem~\ref{F:headline}. Each step triples the number of edges
without raising the treewidth above two. In the width-three skew test
of Theorem~\ref{C:main}, each of the six edges of a tetrahedron
carries its own copy of this network.}
\label{C:fig:expand}
\end{figure}

\paragraph{Prescribed witnesses, relative implications, and variants.}
The treewidth dichotomy extends to arbitrary core graphs: iterating
$\Ctri$ on a nonempty simple graph $G$ yields the width-two test of
Theorem~\ref{C:main}(ii) if $\Ctw G\le 2$, and division-ring
representability otherwise (Theorem~\ref{C:cores}), which also
produces planar bipartite cubic tests of arbitrarily prescribed girth
(Corollary~\ref{C:sparse}) and gives a graphic characterization of
full modular extendability (Corollary~\ref{C:bglclass}). For a
modular geometry every product on a graph of treewidth at most two is
unique (Theorem~\ref{C:unique}), and a prescribed product on such a
graph extends through all depths precisely when it is induced by a
projective completion of the same rank (Theorem~\ref{C:fixed}).

For relative implications---certifying that every division ring
representing $M$ also represents some member of a target family
$\mathcal B$ of rank at most $h$---bounded treewidth still suffices,
but the least uniform treewidth grows linearly with $h$
(Theorem~\ref{C:relativewidth}), while unbounded target rank requires
unbounded treewidth (Corollary~\ref{C:relativeclass}). Combining
these relative tests with minor-closed classes characterizes exactly
which classes detect fields on $K_4^{[n]}$ (Theorem~\ref{C:fields}),
yields bounded-width tests for representability over finite fields of
bounded size (Corollary~\ref{C:smallfield}), and exhibits classes
where unbounded-treewidth tests detect fields while width-three tests
do not.

\paragraph{Forcing a clique minor in a square grid.}
For a simple coloopless matroid $M$ of rank $r\ge 2$, how large must
a square grid be to force a minor in $\TT(M,\Ccyc(K_{s+1}))$ inside
\emph{every} product of $M$ with the grid? The earlier bound
$(2m+4)s+2$ \cite[Section~4]{Sprev} depends linearly on the ground-set
size $m$. For $s\ge 4$ we show that the worst-case least grid side
at rank $r$ has order
\[
  s\sqrt r
\]
with absolute constants (Theorem~\ref{C:gridthm}). The lower bound
comes from a general rank-loss inequality for partitions
(Theorem~\ref{C:budget}) combined with planar density and holds even
for the single binary circuit $U_{r,r+1}$ under arbitrary relabelling.
The upper bound routes a grouped basis through a planar crossing
(Theorem~\ref{C:route}) and transfers all remaining labels by closure,
removing the dependence on $m$. The feasible crossing layers are
characterized intrinsically by flat connectivity inequalities
(Theorem~\ref{C:flat}).

\paragraph{Flag splitting and a single-extension ordinary-power test.}
Finally, we reverse the order of operations: instead of taking a
single symmetric square of products with an infinite graph family, we
fix one finite rank-table extension of $M$ and require full-rank
ordinary symmetric powers of that single extension in all degrees.
Splitting ordinary symmetric powers along a flag of flats
(Theorem~\ref{R:split}) separates degrees across layers and extracts
arbitrary grid products from two auxiliary triangles
(Theorem~\ref{R:extract} and Proposition~\ref{R:wings}). Combined
with contraction identification of two copies
(Lemma~\ref{R:identify}), this yields a compact single-extension
field criterion, combining Theorem~\ref{R:small} and
Corollary~\ref{R:shared}.

\begin{theorem}[Two copies sharing one point]\label{F:shared}
Let $M$ be a loopless matroid of rank $r>0$ on $n$ elements.
Fix $o\in E(M)$. Then $M$ is field-representable if and only if
there is a matroid $P$ of rank $2r+1$ on $2n+r+2$ labels with
the following properties.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Two copies $X=(x_a)$ and $Y=(y_a)$ of $M$ share precisely
the label $x_o=y_o$. Their union has rank $2r-1$.
\item A disjoint independent set $Z$ of size $r-1$ is spanned by
$X\cup Y$. In $P/Z$ the $X$ restriction is still a copy of $M$
and each pair $\{x_a,y_a\}$ has rank one.
\item The four remaining labels $p,p',q,q'$ form triangles
$\{x_o,p,p'\}$ and $\{x_o,q,q'\}$, and $\{p,q\}$ increases the
rank of $X\cup Y$ by two.
\item $P$ admits a full-rank ordinary symmetric power in every
positive degree.
\end{enumerate}
\end{theorem}

For the related question of whether a product with a single
three-point line admitting all ordinary powers already forces field
representability (Conjecture~\ref{R:single}), flag splitting proves
field representability for every minor whose rank drops by at least
two (Theorem~\ref{R:gap}) as well as in the presence of an outside
secant (Proposition~\ref{R:secant}).

\paragraph{Organization.}
Section~\ref{F:pre} develops the unified toolkit of tensor products,
ordinary symmetric powers, simultaneous intersection extensions, and
fixed-rank simultaneous completion in a minor-closed class.
Section~\ref{C:threshold} proves the skew treewidth-three threshold
(Theorem~\ref{C:main}), and Section~\ref{F:fieldthreshold} proves the
width-two field threshold for arbitrary inputs
(Theorem~\ref{F:headline}). Section~\ref{C:prescribed} analyzes core
graphs, uniqueness and extendibility of prescribed width-two products,
edge gluing, and undecidability of failing depth.
Section~\ref{C:relative} establishes the linear treewidth threshold
for rank-bounded relative implications and derives the field-detecting
and bounded-field-size variants. Sections~\ref{C:lower}, \ref{C:upper},
and~\ref{C:groups} prove the sharp $\Theta(s\sqrt r)$ grid bounds and
the flat criterion for crossing layers. Sections~\ref{R:flags},
\ref{R:tri}, and~\ref{F:identify} develop flag splitting, grid
extraction from two triangles, contraction identification, the
single-extension criterion (Theorem~\ref{F:shared}), and the rank-gap
results for a single three-point line. Section~\ref{sec:checks}
summarizes the exact finite checks in \texttt{anc/run.py} and records
open questions.

\section{Tensor products, ordinary powers, and simultaneous completion}
\label{F:pre}

Write $E=E(M)$ and, for $e\in E(N)$, abbreviate $X\times\{e\}$ to
$X_e$ and $\{x\}\times\{e\}$ to $x_e$. Call $E_e$ the \emph{column}
at $e$ and $\{x\}\times E(N)$ the \emph{row} at $x$. For subsets
$A,B\subseteq E(M)$ write their overlap as
\[
  \delta_M(A,B)=r_M(A)+r_M(B)-r_M(A\cup B),
\]
omitting the subscript when the matroid is clear. Call $A,B$
\emph{skew} when $\delta_M(A,B)=0$. We use two routine consequences
of submodularity: a union whose rank equals the sum of the ranks of
disjoint parts is a direct sum on those parts, and the loss of rank
of $X$ under contraction of a disjoint set $D$ is $\delta_M(X,D)$,
which is nondecreasing in either argument. Graph tests are finite,
the expansion $\Ctri$ is applied to simple graphs, and minors may
have loops and multiple edges. Input matroids are finite unless
otherwise indicated.

\subsection{Product calculations and column synchronization}

The following standard consequences of \eqref{C:box} appear in
Las Vergnas~\cite[Lemma~2.2]{LV}, Anderson~\cite[Lemmas~2.2--2.4]{Anderson},
B\'erczi et al.~\cite[Lemmas~4.1, 4.7 and 4.9]{BGL}, and
\cite[Lemma~2.2]{Sprev}.

\begin{lemma}[Ranks, projections and restrictions]\label{C:basic}
In any product, the columns over an independent set of the second
factor form a direct sum. The same holds for rows over an independent
set of the first factor. Conversely, the prescribed fibres in the two
directions, with loops in all positions over loops, and the full
product rank imply all box ranks. Deleting or contracting elements
in either factor can be implemented by minors of every product.
\end{lemma}
\begin{proof}
The independent-set assertions follow by equality of the total rank
with the sum of the ranks. For the converse, a product of bases spans
by the fibre conditions, so its size makes it a basis. Extend bases
of the two subsets to bases of the factors and apply the same
spanning argument to their box.

For contraction of $Z$ in the second factor $N$, contract $E\times Z$.
Extend a basis of $Z$ to one of $Z\cup Y$ by $I\subseteq Y$.
Modulo the contracted columns, $X\times I$ spans $X\times Y$ by the
row conditions. Its rank is unchanged by the direct sum and equals
$r_M(X)|I|$. Deletion is immediate and the roles interchange.
\end{proof}

The box identities also give products for representable inputs. Suppose
that $M$ is represented by columns $v_x$ over a division ring $D$.
Use $v_x$ and $-v_x$ in the two vertex positions of an oriented edge
and zero elsewhere. Row operations on a spanning forest of an edge
set reduce its incidence vectors to independent coordinate vectors,
with all other incidence vectors in their span. The operations use
central coefficients. Thus the box rank is exactly
\eqref{C:box}, including in characteristic two. Loops and parallel
labels can be omitted in a test and restored by adding loops and
parallel copies in every column.

\begin{lemma}[Synchronizing the columns]\label{C:sync}
Suppose $N$ is connected and loopless. A matroid on $D_0\times E(N)$
has every row a copy of $N$ or a row of loops. Suppose further that
columns over every independent set of $N$ form a direct sum.
Then all columns agree as labelled matroids and the whole matroid
is a product of this common matroid with $N$.
\end{lemma}
\begin{proof}
For a circuit $J$ of $N$, $j\in J$ and $X\subseteq D_0$,
\[
 r(X\times J)=\sum_{i\in J-\{j\}}r(X_i).
\]
The omitted positions are spanned row by row. Comparing two omissions
gives equality on that circuit. Connectivity propagates it to all
columns, and a basis of $N$ now gives the full total rank.
\end{proof}

\subsection{Powers and induced minors}
We use full-rank ordinary powers in the convention of
\cite[Definition~2.12]{Anderson}, following \cite{Mason}.
For a finite set $E$ denote by $\Sym^i E$ the multisets of
size $i$ on $E$, written as monomials. An \emph{ordinary chain}
through degree $d$ on $M$ consists of matroids $Q_i$ on
$\Sym^i E(M)$, $1\le i\le d$, with $Q_1=M$ and
\[
                 r(Q_i)=\binom{r(M)+i-1}{i}.
\]
Multiplication by any word of degree $j-i$ without a loop
identifies $Q_i$ with its image restriction in $Q_j$, for
$i\le j\le d$. A word divisible by a loop labels a loop.
In degree two this is exactly the condition of
Section~\ref{C:intro}. For equivalent square formulations see
\cite[Theorem~2.1]{JT}. The degree-$d$ matroid, with the
required lower levels, is an ordinary power. We only need the
case $d=2$ until Section~\ref{R:flags}.

In each degree the monomials on any basis are a basis, by
successive substitutions in one letter and the total rank.
In particular the conditions in lower degrees follow from a
formulation that imposes full rank at the top and identifies
the lower levels on all their prescribed slices. Over a field,
write each vector as a linear form and take products of these
forms. Nonzero polynomial multiplication is injective. A change
of variables taking basis forms to indeterminates proves the rank
formula.

\begin{lemma}[Induced chains]\label{lem:symminor}
An ordinary chain through degree $d$ induces such a chain on
every minor of the original matroid. To contract a set, in each
degree contract all multiples of any label of that set and keep
the labels on the remaining alphabet.
\end{lemma}
\begin{proof}
This is the minor operation of \cite[Theorem~2.20]{Anderson},
also discussed in \cite[Section~5]{Sprev}. Restriction follows
by extending bases. For contraction it suffices to treat one
nonloop $c$. The $c$-multiples are spanned by the corresponding
part of the monomial basis on a basis containing $c$. The
complementary part gives the new rank. If $x,c$ are independent,
choose a basis containing both. The $x$-multiples and the
$c$-multiples are spanned by their two parts of this monomial
basis. After contracting the common basis part, their remaining
spans are skew. The common part spans the multiples of $xc$.
Thus within the $x$-multiples contraction has exactly the effect
of contracting the multiples of $xc$, which gives the required
multiplication rule from the preceding quotient degree. A letter
parallel to $c$ now gives only loops, and old loops may be
deleted and restored. Iterating proves the claim.
\end{proof}

\begin{proposition}[Mixed terms of a square]\label{R:pair}
A finite direct sum admits an ordinary symmetric square precisely
when each summand does and any two distinct summands admit a
tensor product. In every such square the pure and mixed terms
form a direct sum of these squares and products.
\end{proposition}
\begin{proof}
In a sum of ranks $r_1,\ldots,r_s$ the monomial basis divides
into the pure pairs and the pairs with letters in distinct
summands. Each part spans all labels of its type by substitutions
in the corresponding summands. Since
\[
              \sum_i\binom{r_i+1}{2}+\sum_{i<j}r_ir_j
                   =\binom{1+\sum_i r_i}{2},
\]
all ranks are attained and the parts form a direct sum.
The row rules give squares on pure pairs and products on mixed
pairs by Lemma~\ref{C:basic}. Conversely, take the direct
sum of any such choices. The row at a nonloop consists of
one copy of every summand, in distinct parts. The displayed
identity gives the full rank.
\end{proof}

For instance, the Fano and non-Fano planes admit squares over
different fields, but no tensor product with one another
\cite[Theorem~7.5(a) and Remark~7.8]{BGL}. Their direct sum
therefore has no square. This example illustrates why the
square requirement on a product can distinguish a disconnected
input from the list of its individual components.

\subsection{Simultaneous intersection extension}

If $\delta_M(A,B)>0$, extend a basis of $B$ by $J\subseteq A$ to span
$A\cup B$ and choose $x\in A-\cl_M J$ (possible since
$|J|=r_M(A)-\delta_M(A,B)$). Then
\begin{equation}\label{C:one}
 A_0=J\cup\{x\},\qquad \delta_M(A_0,B)=1,\qquad
 r_M(J\cup B)=|J|+r_M(B).
\end{equation}
The value one supplies exactly the needed upper bound on every
set of new labels.

\begin{theorem}[Simultaneous intersection extension]\label{C:edge}
Suppose $\Ccyc(G)$ is connected and loopless and has at least one
element. Given $A,B\subseteq E(M)$ with $\delta(A,B)>0$, every
product with $\Ccyc(\Ctri G)$ has a minor in
$\Cprod(M+p,\Ccyc(G))$ where $M+p$ is a rank-preserving extension
of $M$ by a nonloop in the closures of $A$ and $B$. On the old
columns of $G$ this minor retains the original restriction exactly.
\end{theorem}

\begin{proof}
Orient each old edge $e=uv$ arbitrarily. Write $a_e=uw_e$ and
$b_e=vw_e$ for its two new arms. In the given product $P$ with $\Ccyc(\Ctri G)$, contract
\[
 F=\bigcup_e F_e,\qquad
 F_e=J_{a_e}\cup B_{b_e},
 \qquad p_e=x_{a_e}.
\]
This local choice is the one-point version of the intersection
construction of B\'erczi et al.\ \cite[Theorem~5.1]{BGL},
also used in \cite[Section~3]{Sprev}. We check that the
contractions can be made at every edge simultaneously and that
they preserve the product on the old columns.

\smallskip\noindent
\emph{Preservation.}
Put $U=E\times E(G)$. In $P/U$ the two arms at each private vertex
are parallel label by label, and choosing one arm per vertex gives
a forest in the contracted graph. Lemma~\ref{C:basic} gives
\[
 r_{P/U}(F)=\sum_e (|J|+r_M(B))\ge r_P(F).
\]
Equality follows. Hence $F$ is skew to $U$. Moreover each $p_e$
survives. Indeed, in $P/F_e$ it is a nonloop by independence of
the two arm columns and $x\notin\cl_M J$. The argument for all
other private vertices works with the entire triangle at $e$
adjoined to $U$. Consequently $F-F_e$ is skew to this enlarged
set, so it cannot kill $p_e$ after $F_e$ is contracted.

\smallskip\noindent
\emph{Incidences.}
In $P/F$, $B_e$ spans $B_{a_e}$ by the triangles. Together with
the contracted $J_{a_e}$ this gives $p_e$. In the other direction,
$(A_0)_e$ spans $J_{b_e}$ modulo $F$, then $x_{b_e}$ because
$x\in\cl_M(J\cup B)$, and finally $p_e$. Thus every enlarged
column is spanned by its old column.

\smallskip\noindent
\emph{Row rank.}
For $Y\subseteq E(G)$ put $d=r_{\Ccyc(G)}(Y)$. In $P/F$ the set of
new labels on $Y$ is contained in
\[
 \cl(A_0\times Y)\cap\cl(B\times Y).
\]
By submodularity the rank of this intersection is at most
$\delta_M(A_0,B)d=d$, since all old ranks were preserved.
The new labels on a forest basis of $Y$ are independent, being
nonloops in the closures of independent columns. Thus the new
row is exactly $\Ccyc(G)$. The enlarged columns over any forest
are still a direct sum, so Lemma~\ref{C:sync} proves the claim.
\end{proof}

An overlap of dimension two would allow rank four on a triangle.
Knowing merely that each new label lies in the prescribed
intersection would then leave open the one dependence needed on that
triangle. This explains the trimming in \eqref{C:one}.

\begin{corollary}[Filling the entire overlap]\label{C:fullmeet}
In Theorem~\ref{C:edge} one may obtain a set of new labels in the
two closures of rank $\delta(A,B)$, with restriction
$(M|A)/J$. Moreover, if one attaches $b$ private triangles to
each edge, $b$ prescribed pairs of positive overlap can all be treated in that single
round. The resulting expanded product still preserves every old
rank.
\end{corollary}
\begin{proof}
Keep a separate new row for each $x\in A-J$, using the same
contraction set $F$. For $x\in\cl J$ the new row consists of
loops. For every other $x$ apply the rank-one argument to
$J\cup\{x\},B$. Inside a fixed column the restriction to the
new labels is $(M|A)/J$ by the direct sum of the two arms and
skewness of the remaining contractions. Its rank is
$r(A)-|J|=\delta(A,B)$. Every new point is spanned by the
corresponding old column, so forest direct sums and
Lemma~\ref{C:sync} hold for all the rows together.

For several requests use separate private vertices, taking the
union of their contraction sets. The proof of skewness works
word for word because the private vertices remain distinct after
contracting the old graph. For a given pair the contractions of
the other requests are skew even to the whole graph consisting
of the old edges and the private triangles of that pair. Thus
the individual row calculations persist. Apply
Lemma~\ref{C:sync} once to the joint system.
\end{proof}

For a pair of subsets $A,B$ a modular extension step adjoins
a set of rank $\delta(A,B)$ lying in both closures. For zero
overlap the empty set suffices. An input is \emph{fully modular
extendable} if, for every positive integer $n$, one can carry
out $n$ successive steps, allowing a new arbitrary pair in each
extension, as in \cite[Section~2]{BGL}. The quantifier over pairs
at each step precedes the choice of the next extension.
In particular a product with $\Ccyc(K_2^{[n]})$ permits $n$ such
steps, by Corollary~\ref{C:fullmeet} applied from the last round
back to the initial edge. The reverse implication at a fixed
depth does not follow from this argument.

Let $\mathcal C$ be a minor-closed class of finite matroids and let
$G$ be a finite graph such that $\Ccyc(G)$ is connected, loopless,
and nonempty (properties inherited by every $G^{[n]}$). Say that $M$
\emph{passes on $(G^{[n]})$ in $\mathcal C$} if
$\TT(M,\Ccyc(G^{[n]}))\cap\mathcal C$ is nonempty for every $n\ge0$.
When $\mathcal C$ is the class of all finite matroids we also say that
$M$ is \emph{admissible for $G$}; when $G=K_2$ (so
$\Ccyc(G^{[n]})=N_n$) and $\mathcal C$ is fixed from context we say
that $M$ \emph{passes in $\mathcal C$}; when $G=K_4$ we say that $M$
is \emph{admissible in $\mathcal C$}.

\begin{corollary}[Preserving a minor-closed class]\label{F:edgeclass}
Suppose $M$ passes on $(G^{[n]})$ in a minor-closed class $\mathcal C$
and $A,B\subseteq E(M)$ satisfy $\delta_M(A,B)>0$. Then $M$ has a
rank-preserving one-element extension $M+p$ that passes on $(G^{[n]})$
in $\mathcal C$ and satisfies $p\in\cl(A)\cap\cl(B)$, with $p$ a
nonloop.
\end{corollary}
\begin{proof}
For each $n\ge0$ apply Theorem~\ref{C:edge} to a product in
$\TT(M,\Ccyc(G^{[n+1]}))\cap\mathcal C$ with base graph $G^{[n]}$.
The resulting product in $\TT(M+p,\Ccyc(G^{[n]}))$ is a minor of the
original product and therefore lies in $\mathcal C$. Since there are
only finitely many labelled one-point extensions on $E(M)\cup\{p\}$,
one choice occurs for unbounded $n$, and restricting the graph factor
by Lemma~\ref{C:basic} gives it at every smaller depth as well.
\end{proof}

\subsection{Simultaneous completion at fixed rank}

We now iterate Corollary~\ref{F:edgeclass} across all components
simultaneously. This unifies the fixed-rank incidence completions of
\cite[Section~3]{Sprev} for arbitrary core graphs $G$, arbitrary
minor-closed classes $\mathcal C$, and possibly disconnected inputs.
Simultaneous completion will be essential in
Subsection~\ref{F:disconnected} when comparing characteristics across
distinct components at a common finite stage.

\begin{proposition}[Simultaneous completion at fixed rank]\label{C:geometry}
Let $\mathcal C$ be a minor-closed class of finite matroids and let
$G$ be a finite graph with $\Ccyc(G)$ connected, loopless, and
nonempty. Let $M$ be a finite simple matroid passing on $(G^{[n]})$
in $\mathcal C$, and suppose every connected component of $M$ has
rank at least three. Then $M$ embeds as a restriction in a direct sum
of at most countable projective geometries, one of the same rank for
each component. Every finite subset of the union is contained in a
finite simple stage passing on $(G^{[n]})$ in $\mathcal C$, with the
same number of components and the same component ranks. At rank three,
projective geometry here allows an arbitrary projective plane. Every
component of rank at least four is representable over a division ring.
\end{proposition}
\begin{proof}
At each stage, consider all pairs of subsets $(A,B)$ lying within a
single component of the current finite stage with $\delta(A,B)>0$.
Treat them one by one using Corollary~\ref{F:edgeclass} on the whole
matroid. If a point in $\cl(A)\cap\cl(B)$ already exists in the
current stage, keep it. Otherwise the new nonloop $p$ cannot be
parallel to any old point (since such an old point would already lie
in both closures), so simplicity is preserved. Since $p$ lies in the
closure of its component, that component's rank does not increase;
being a nonloop not parallel to any old point, $p$ belongs to a
circuit with old points of that component, so the component remains
connected. The sum of component ranks remains equal to the total rank,
so the direct sum decomposition persists. After treating the finite
list of pairs from one stage, repeat on the enlarged configuration.

On the union of the stages, the rank of every finite set is stable.
Since all component ranks are finite, assign any subset the maximum
of the ranks of its finite subsets; independent sets are finite of
size at most $r(M)$, augmentation holds in a common finite stage, and
every pair of sets within a component having positive overlap has a
common point in its closures by taking finite spanning subsets.
Within each component every two distinct coplanar lines therefore
meet. For any two distinct points $x,y$ in the same component, choose
a circuit $D$ containing them in a common connected stage. A witness
for $\{x,y\}$ and $D-\{x,y\}$ supplies a third point on the line $xy$,
because neither $x$ nor $y$ lies in $\cl(D-\{x,y\})$. This verifies
the projective incidence axioms, with Veblen's axiom following from
coplanarity.

Incidence span agrees with matroid closure. Closure is line closed;
conversely, if $p\notin\cl Z$ and
$w\in\cl(Z\cup\{p\})-(\cl Z\cup\{p\})$ within a component, a witness
for $Z$ and $\{p,w\}$ places $w$ on a line joining $p$ to a point of
$\cl Z$, and induction on a basis of $Z$ proves agreement. In rank at
least four the Veblen--Young theorem, in the form of
\cite[Proposition~2.10]{BGL}, supplies projective coordinates over a
division ring.
\end{proof}

\section{The treewidth-three threshold for skew representability}
\label{C:threshold}

Proposition~\ref{C:geometry} already supplies division-ring
coordinates in rank at least four for any core graph $G$ with
$\Ccyc(G)$ connected, loopless, and nonempty. Rank three requires a
separate argument: a single tetrahedron core forces Desargues' axiom
in every finite stage of the completion, whereas every graph of
treewidth at most two admits products with every modular geometry and
hence with every rank-three matroid.

\subsection{A Desargues implication on six graph edges}

B\'erczi et al.\ \cite[Theorem~7.9, (7.24)]{BGL} already
exclude the non-Desargues matroid from products with $\Ccyc(K_4)$.
Their inequality in fact implies the local incidence statement
below. We give a spatial contraction proof and then identify
exactly the specialization of their inequality.

The following implication is local. Its hypotheses refer only to a
finite portion of a plane and make sense in a rank-three matroid with
incomplete lines. Write $ab$ for the line spanned by two points of a
simple matroid.

\begin{theorem}[The tetrahedron forces converse Desargues]\label{C:k4}
Suppose a simple rank-three matroid passes $K_4$. Let
$p_1,p_2,p_3$ and $q_1,q_2,q_3$ be two bases with $p_i\ne q_i$.
For $i<j$ suppose the lines $p_ip_j,q_iq_j$ are distinct and meet
in a point $h_{ij}$ on a common line $H$ containing none of the six
vertices. If $p_1q_1$ and $p_2q_2$ are distinct and meet in $y$, then
$y\in p_3q_3$.
\end{theorem}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[line join=round,scale=1.04]
\coordinate (a) at (0,0);\coordinate (c) at (4,0);
\coordinate (d) at (2,3.45);\coordinate (o) at (2,1.2);
\draw[very thick,teal!80!black] (a)--node[below] {$H$}(c);
\draw[very thick,orange!80!black] (a)--node[above left] {$X$}(d)
 --node[above right] {$Y$}(c);
\draw[thick] (a)--node[pos=.47,above=1pt]{$A$}(o)
 --node[pos=.53,above=1pt]{$C$}(c) (o)--node[right]{$D$}(d);
\foreach \n in {a,c,d,o}\fill (\n) circle(1.8pt);
\node[left] at (a) {$a$};\node[right] at (c) {$c$};
\node[above] at (d) {$d$};\node[below] at (o) {$o$};
\begin{scope}[shift={(5.6,0.25)}]
\node[anchor=west,align=left,text width=5.4cm] at (0,1.4) {
$X=p_1p_2,\quad Y=q_1q_2$\\[4pt]
Contract $H$ on $ac$.\\[3pt]
Contract $X,Y$ on $ad,cd$.\\[3pt]
The $D$ column contains the\\
intersection of two lifted lines.};
\end{scope}
\end{tikzpicture}
\caption{The two contractions use five units of rank. Four remain for
the spatial configuration.}
\label{C:tetra}
\end{figure}

\begin{proof}
Label the vertices $o,a,c,d$ as in Figure~\ref{C:tetra}.
Write $A_z,C_z,D_z$ for the three spoke copies of a point $z$,
and use the same notation for subsets. Let $A,C,D$ also denote the
full spoke columns. Start in an arbitrary product.

\smallskip\noindent
\emph{Two planes.}
Contract $H_{ac}$. Each of $A,C$ retains rank three by the forest
rule. Their union now has rank four because $E_{ac}$ is spanned
by them. The separate column $D$ is still skew to both together.
For $z\in H$, $A_z$ and $C_z$ are parallel. For $z\notin H$,
$C_z\notin\cl A$ and $A_z\notin\cl C$. Indeed contracting $A$ as
well identifies the $C$ column with the $ac$ column modulo $H$.
Choose $e$ on $ac$ with a label outside $H$. All such choices are
parallel and $e$ is outside both planes. Projecting by $e$ identifies
$A_z$ and $C_z$ for every $z$, and preserves $A$.

\smallskip\noindent
\emph{A third plane through two lines.}
Set $X=p_1p_2$, $Y=q_1q_2$ and now contract
$F=X_{ad}\cup Y_{cd}$. It costs at most three units since the two
copies of $h_{12}$ are parallel or loops by the triangle $acd$.
Even over $A\cup C$ it costs three. In that contraction its two
parts coincide label by label with $D_X,D_Y$, whose union spans
$D$. Thus contracting $F$ preserves the whole restriction on
$A\cup C\cup\{e\}$. Also $D_z$ becomes parallel to $A_z$ for
$z\in X$ and to $C_z$ for $z\in Y$. These labels survive, by the
triangle on each spoke pair and the survival of the corresponding
old points. The column $D$ retains rank three, since $A_X$ has rank
two and $C_{q_1}$ lies outside $A$. Hence its entire matroid is
unchanged. Here and below, a contraction preserving the total rank
of a disjoint set preserves every rank on it by submodularity.

\smallskip\noindent
\emph{The incidence.}
Write $L_i=\{A_{p_i},C_{q_i}\}$. Each has rank two. For $i\ne j$,
$L_i\cup L_j$ has rank three. The two corresponding side lines
contain the identified copies of $h_{ij}$, giving the upper bound,
and $C_{q_i}$ is outside $A$, giving the lower bound. The union of
the three $L_i$ has rank four. In the third plane the point $D_y$
is in both $\cl L_1$ and $\cl L_2$. Thus it belongs to
\[
 \cl(L_1\cup L_3)\cap\cl(L_2\cup L_3)=\cl L_3.
\]
The equality follows because the left side contains $L_3$ and
has rank at most $3+3-4=2$.

Project by $e$. Each $L_i$ retains rank two since $p_i\ne q_i$.
Since $D_y$ is a nonloop in the span of $L_1$ before projection
and the projection preserves every rank on that span, $D_y$
remains a nonloop. In this projection it lies
on the two distinct lines $A_{p_1}A_{q_1}$ and $A_{p_2}A_{q_2}$.
Their intersection has rank one and contains $A_y$. Hence $D_y$
is parallel to $A_y$ and the third incidence gives the assertion.
\end{proof}

\begin{remark}[The earlier inequality]\label{C:bgl}
In \cite[Theorem~7.9]{BGL} take singletons in the cyclic
order given in this table.
\[
\begin{array}{c|ccc|c}
 &1&2&3&D\\\hline
 A_i&p_1&q_1&h_{13}&h_{12}\\
 B_i&p_2&q_2&h_{23}&\\
 C_i&q_3&p_3&y&
\end{array}
\]
If the conclusion failed, the six side triples and three
centre triples in the right side of (7.24) would all have rank two.
The three unions of corresponding sides on the left would each
have rank three since the paired lines are distinct. The remaining
triples $A_3B_3C_1,C_1C_2C_3$ have rank three by axis avoidance
and the presumed failure, respectively. The set $A_1A_2B_1B_2$
spans by distinctness of the first two connectors. The two sides
of (7.24) would therefore have the respective values
\[
 3(2\cdot3+2+2+1)+1+3+3+3=43,\qquad
                         2\cdot9\cdot2+2+4=42.
\]
This contradicts the inequality. In particular the ten-point obstruction
below is the one in \cite[Section~7.3]{BGL}, with a relabelling. The
additional step needed for the graphic test is to enforce these
incidences after arbitrary rounds of completion.
\end{remark}

\begin{corollary}\label{C:plane}
If every finite restriction of a projective plane passes $K_4$,
the plane is coordinatizable over a division ring.
\end{corollary}
\begin{proof}
Apply Theorem~\ref{C:k4} to the finitely many points involved in a
proper converse Desargues configuration, including its three side
intersections and the intersection of two connectors. One may
reorder the connectors to get two distinct ones, since the $p_i$
are noncollinear. This is Desargues' axiom in the dual plane.

To make the usual nondegeneracy convention explicit, consider two
triangles in the dual plane perspective from a point distinct from
all six vertices, with the three corresponding side pairs distinct.
In this nondegenerate case take each connector to be defined.
If a corresponding vertex were common to both triangles, two
side intersections would already coincide. The centre lies off
every side, since a centre on a side forces the
corresponding sides to coincide. Thus in the original plane the
axis avoids all six vertices. The corresponding side intersections
in the original plane are the duals of the three distinct connectors.
Distinctness follows again from avoidance of the sides. These are
precisely the incidences used above.

Now use the classical coordinatization theorem for Desarguesian
planes, as stated in Kostrikin and Manin~\cite[Chapter~3,
Theorem~9.9]{KMgeometry}. Dualizing a coordinatized plane amounts to
using the opposite division ring, by taking annihilators.
\end{proof}

\begin{example}[Ten labels suffice to obstruct the tetrahedron]\label{C:ten}
Use ten points $p_i,q_i$ for $1\le i\le3$, $h_{ij}$ for $1\le i<j\le3$,
and $y$. Prescribe the nine three-point lines
\[
 \{p_i,p_j,h_{ij}\},\quad\{q_i,q_j,h_{ij}\}\quad(i<j),
 \qquad \{h_{12},h_{13},h_{23}\},\qquad
 \{p_i,q_i,y\}\quad(i=1,2).
\]
All other pairs determine two-point lines. No pair occurs twice.
Taking all triples off these nine lines as bases gives a simple
rank-three matroid. Indeed if a pair from a basis could be completed
by none of the points of a second basis, that second basis would
lie on the line of the pair. This proves basis exchange. The matroid
is connected, since the displayed circuits connect all points.
This is the non-Desargues configuration. It violates the conclusion
of Theorem~\ref{C:k4} and therefore fails $K_4$. The next subsection
shows that it passes every graph of treewidth at most two.
\end{example}

\subsection{Why all tests of width two miss the obstruction}

A modular geometry $L$ means a simple finite-rank matroid,
possibly with infinitely many points, whose flats satisfy
\begin{equation}\label{C:mod}
 r(X)+r(Y)=r(X\vee Y)+r(X\wedge Y),
 \qquad X\vee Y=\cl(X\cup Y),\quad X\wedge Y=X\cap Y.
\end{equation}
Every projective plane has this property. We first construct
products over these geometries. There is no assumption about
coordinates.

\begin{lemma}[Triangle and amalgamation]\label{C:amalgam}
A modular geometry $L$ has a product with a triangle.
If two finite-rank matroids $P_1,P_2$ on $E_1,E_2$ have the common
restriction $L$ on $S=E_1\cap E_2$, they admit an amalgam of rank
$r(P_1)+r(P_2)-r(L)$.
\end{lemma}
\begin{proof}
For three sets of labels with closures $X_1,X_2,X_3$ in $L$, define
\[
 f(X_1,X_2,X_3)=\sum_i r(X_i)-r(X_1\wedge X_2\wedge X_3).
\]
Enlarging one coordinate increases the rank of the meet by at most
the rank increment in that coordinate, by \eqref{C:mod} with the
other two held fixed. Thus $f$ is increasing. To see submodularity,
the meet of three coordinates preserves componentwise meets and
takes componentwise joins to a flat containing the join of the two
meets. Apply \eqref{C:mod} to each term. For the intersection of
the actual label sets their closures are contained in the respective
meets, which suffices by monotonicity. The formula is normalized,
integral and of singleton rank one. It is a matroid rank function
and the box ranks are immediate.

For the amalgam, let $X_i=X\cap E_i$ and take
\begin{equation}\label{C:glue}
 f(X)=\min_{\substack{Z\text{ flat of }L\\Z\supseteq X\cap S}}
 \bigl(r_1(X_1\cup Z)+r_2(X_2\cup Z)-r_L(Z)\bigr).
\end{equation}
It is increasing. For minimizers $Z,W$ use $Z\wedge W$ at the
intersection and $Z\vee W$ at the union. Closing $Z\cup W$ in
$S$ changes neither rank on the two sides. Submodularity on
each side and \eqref{C:mod} for the subtracted term prove
submodularity. For $X\subseteq E_1$ the second rank cancels the
subtraction, and $Z=\cl_L(X\cap S)$ attains $r_1(X)$.
This also works on side two. Hence the normalized integer function
has the right singleton bounds. At the full set only $Z=S$ occurs.

For infinite ground sets these formulas are read on finite subsets.
Each rank argument depends only on the closures of the input sets
on its two sides, so finite bases suffice. Equivalently the finite
restrictions define a matroid by taking as independent the finite
sets of rank equal to their size. All ranks have a common finite
bound.
\end{proof}

A tree decomposition of a graph is a tree of bags of vertices,
covering every vertex and both ends of every edge, with the bags
containing a given vertex forming a connected subtree. Its width
is one less than the maximum bag size. Treewidth $\Ctw$ is the least
possible width. A 2-tree is built from an edge by repeatedly attaching
a new vertex to both ends of an existing edge.

\begin{proposition}\label{C:all2}
Every restriction of a modular geometry passes every graph of
treewidth at most two.
\end{proposition}
\begin{proof}
First take a 2-tree. Begin with one copy of $L$ and at each new
triangle use Lemma~\ref{C:amalgam} over the shared column. Each step
increases the rank by $r(L)$ and preserves all old restrictions.
Every row remains graphic. Indeed every new triangle is present in
that row, and a spanning tree of the old graph together with one new
arm spans the enlarged row. Its rank increases by one for every
nonloop row, since a full new arm contributes $r(L)$ over all old
columns. More explicitly, the old columns and that arm span
everything by the triangles, so the arm is skew to the old columns.
Every old path between the ends of the shared edge spans that edge,
and the two arms together span the shared edge. Either arm is
spanned by the other and the old path. Each edge of the path
is spanned by the remaining path edges and both arms, by
first spanning the shared edge. Thus every circuit of the enlarged graph has each of its
positions spanned by the rest. A spanning tree therefore spans
the row, and its size equals the rank. Lemma~\ref{C:basic} gives
the product. Restrict to the desired labels.

For completeness, any simple graph of width at most two with at
least two vertices is a subgraph of a 2-tree. Fill each bag to a
clique, remove leaf bags contained in their neighbours, and remove a
vertex confined to a leaf bag, or any vertex in a single remaining
bag. Its remaining neighbours form a clique of size at most two.
Continue, then reverse the order starting with the final two
vertices joined by an edge. At each step the required neighbours
fit on an existing edge, adding extra adjacencies when necessary.
Restrictions of products give the assertion. Isolated vertices have
no effect, and loops or parallel edges can be restored directly.
\end{proof}

\begin{lemma}[Free completion in rank three]\label{C:free}
Every finite simple rank-three matroid embeds as a restriction of
a countable projective plane.
\end{lemma}
\begin{proof}
View the matroid as its points and lines, including two-point lines.
To intersect two disjoint lines add one fresh point to both. To
thicken a two-point line add one fresh point to it. In either
operation all uncovered pairs involving the new point become
two-point lines. No pair is covered twice, and all old collinearities
and noncollinearities stay unchanged. As in Example~\ref{C:ten} these
are simple rank-three matroids. In each round process all defects
present at the start of that round, skipping those already repaired.
The union has intersecting lines and at least three points on each
line. It contains a quadrangle. Indeed, take noncollinear $a,b,c$,
take $d$ on $ab$ distinct from both ends and take a third point of
$cd$. This last point avoids the three sides of $abc$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{C:main}]
Representable inputs pass every graph. For the converse in (i),
simplify, and use Proposition~\ref{C:geometry} if the rank is at
least three. In rank three every finite part of the plane is in a
stage passing $K_4$, so Corollary~\ref{C:plane} applies. Rank at
most two is representable over $\QQ$. For (ii), (a) implies (c)
by the same completion in ranks at least four, and (c) implies
(b) by Lemma~\ref{C:free} and Proposition~\ref{C:all2}. The graphs
in (a) are 2-trees, proving the remaining implication.

A forest has free cycle matroid, so independent copies of $M$
suffice. Each triangle addition attaches a three-vertex bag to a
bag containing its base edge. Thus $K_4^{[n]}$ has width at most
three, and equality follows since the four vertex subtrees of
a clique intersect pairwise and hence have a common bag. The lower
bound follows from Example~\ref{C:ten} and (ii).
\end{proof}

\section{Symmetric squares and the width-two field threshold}
\label{F:fieldthreshold}

We now prove Theorem~\ref{F:headline}. First we show that imposing an
ordinary symmetric square on the products with $N_n=\Ccyc(K_2^{[n]})$
forces Pappus incidences in every projective plane arising from
Proposition~\ref{C:geometry}, settling connected inputs. Then we use
the mixed terms of the symmetric square and finite characteristic
records to force a single common characteristic across all components
of an arbitrary disconnected input.

\subsection{Pappus incidences and connected inputs}\label{F:plane}

The ordinary symmetric square condition has more force on
projective planes than the exclusion of a single exact
configuration might suggest. Extra collinearities in a failure
of Pappus must be allowed.

\begin{lemma}[Incidence form of the square obstruction]\label{C:pappus}
Let two distinct lines in a simple rank-three matroid carry
respectively $0,1,2$ and $3,4,5$, all six distinct and off the
intersection of the lines. Suppose the cross intersections
$6,7,8$ exist, with incidences
\[
                  156,\quad246,\quad057,\quad237,\quad048,\quad138.
\]
If the restriction to these points admits an ordinary full-rank
symmetric square, then $6,7,8$ are collinear. Additional incidences
among the nine labels are allowed.
\end{lemma}
\begin{proof}
We check the rank certificate of \cite[Section~5]{Sprev}
under these weaker hypotheses. This point matters because a
failure of Pappus in an abstract plane need not induce exactly
the usual non-Pappus matroid.
All three intersections are outside the base lines by the defining
crosses. They are distinct, since two of the crosses would otherwise
share a second point besides a common base vertex on two distinct
lines. Write $ij$ for an unordered pair in the square and set
\[
 Z=\{00,15,24,36,78\},\quad
 S=\{00,05,15,23,34\},\quad
 T=\{00,04,24,13,35\}.
\]
From $S$ successively span $25,07,24,36,47,78$, using rows
$5,0,2,3,4,7$ respectively and incidences $012,057,345,246,237,048$. Thus $S$ spans $Z$.
Interchanging $1,2$ and $4,5$ and $7,8$ in the deductions shows
that $T$ spans $Z$ too. This only uses the listed incidences.
The union $S\cup T$ spans the full row at $0$ using $00,05,04$, and
then the row at $1$ using $01,15,13$. Together with $34$ these
span the square, since $3,4$ are both outside the line $012$.
Indeed, given the full rows at $i,j$ and a pair $uv$ off their
line in both entries, $ui,uj,uv$ span the row at $u$, and the
three basis rows span the square. Apply submodularity to
$\cl S,\cl T$. Since $Z$ lies in the intersection of these two
flats, we get $r(Z)\le5+5-6=4$.

From $Z$ and $01$ successively span $02,17,28,37,38$ by
using rows $0,1,2,7,8$ respectively.
If $678$ were independent, $36,37,38$ would span the full
row at $3$ and in particular $23$. The row at $2$ would follow
from $02,24,23$, since $0$ is outside $345$. Finally $00$
has both entries outside the line $23$, so we would have rank
six, contradicting $r(Z\cup\{01\})\le5$.
\end{proof}

\begin{corollary}[A finite list for planes]\label{C:eight}
Form eight labelled simple rank-three matroids by starting with the
eight triples in Lemma~\ref{C:pappus}, including the two base lines,
and adding any subfamily of
\[
                  036,\qquad147,\qquad258
\]
as three-point lines. Take all remaining lines to have size two.
A projective plane is Pappian precisely when it contains none
of these eight restrictions.
\end{corollary}
\begin{proof}
All the listed triples together use each pair at most once, so
each choice defines a matroid. Indeed call an unlisted
triple a basis. For any two labels of a basis, the line they
span is the pair itself or its unique listed completion. A second
basis has a point outside this line and therefore supplies the
required exchange. Each gives a failure of Pappus.
Conversely take a failure with six distinct base points away
from the intersection. The three crosses lie outside both base
lines and are distinct. A cross line already contains one point
from each base and cannot contain either other cross point.
Indeed each of the latter has a defining line through one of those
two base points, different from the cross line under consideration.
A triple with two cross points and one old point is impossible
for the same reason, since the four defining lines of two crosses
visit all six base points. The three cross points are noncollinear
by failure. With a single cross point the only possible additional
incidence uses the two base points left over by its defining lines.
This gives exactly the three options displayed above.
Permuting the three indices simultaneously within $012$, $345$
and $678$ permutes the options arbitrarily while preserving the
original lines. Hence the eight choices give exactly four
isomorphism types, distinguished by their number of three-point
lines.
\end{proof}

Consequently a connected input is field-representable if and
only if for every $n$ it has a product with $N_n$ avoiding the
four isomorphism types as minors. For necessity take incidence
products and use Pappus' theorem on all represented minors.
For sufficiency use Proposition~\ref{C:geometry} in the class
excluding the list and apply the same coordinatization as in the
next proof. We do not assert minimality of this list.

\begin{theorem}[Width two for the field test]\label{C:width2field}
A connected finite matroid $M$ is representable over a field if
and only if for every $n\ge0$ some product in
$\TT(M,\Ccyc(K_2^{[n]}))$ admits an ordinary full-rank symmetric
square.
\end{theorem}
\begin{proof}
The forward direction uses incidence columns and ordinary products
of linear forms over that field. For the converse, represent a simple input of rank two by distinct points of a rational line, with rank one and zero immediate. In higher rank pass to the simplification, since the hypotheses descend by restriction and loops and parallel copies can be restored. Use the class of matroids admitting ordinary symmetric squares,
which is minor-closed by Lemma~\ref{lem:symminor}. Apply
Proposition~\ref{C:geometry} in this class.
Every finite restriction of the completed geometry has a square,
since it belongs to a finite stage and that stage is a column
of such a product. Every plane in it therefore satisfies Pappus'
axiom by Lemma~\ref{C:pappus}. With six distinct base points, the only remaining case has one
of them at the intersection. Relabel it as $0$. The crosses
$05$ with $23$ and $04$ with $13$ then both give $3$, so
collinearity holds automatically.

The Pappian space criterion, with the convention that
the original six points avoid the intersection, is
\cite[Theorems~3.5--3.7 and 3.10]{BP}. It gives a vector space
over a field in every projective dimension at least two. See
also \cite[Chapter~3, Theorem~9.11]{KMgeometry}. Since matroid
closure agrees with incidence span, restriction gives the
desired representation.
\end{proof}

\begin{proposition}[What remains at width one]\label{C:forestfield}
For any finite matroid $M$ the corresponding square-constrained
test on all forests is equivalent to the conjunction of the
existence of an ordinary full-rank symmetric square of $M$ and
the nonemptiness of $\TT(M,M)$.
\end{proposition}
\begin{proof}
The edge set of a forest is free. A product with its cycle
matroid is therefore the direct sum of one copy of $M$ per edge,
by Lemma~\ref{C:basic}. Apply Proposition~\ref{R:pair} to
these copies. Two edges suffice to force both conditions.
\end{proof}

In particular the sharp lower bound for testing division-ring
representability without squares in Theorem~\ref{C:main} does
not decide the optimal width of the present field test. We leave
open whether the two conditions of Proposition~\ref{C:forestfield}
already force field representability, even on connected inputs.

\subsection{A common characteristic across disconnected inputs}\label{F:disconnected}

A product with a graph splits over the components of its
input. Indeed the box ranks of the parts add to the full rank.
Requiring a square couples those components. 

\begin{lemma}[A mixed block forces joint coordinates]\label{C:mixed}
Let $A,B$ be connected matroids of ranks at least two. Suppose
that for arbitrarily large $n$ some product with first factor
$A\oplus B$ and second factor $\Ccyc(K_2^{[n]})$ admits a
full-rank symmetric square. There is a division ring representing
both $A$ and $B$.
\end{lemma}
\begin{proof}
Write $N=\Ccyc(K_2^{[n]})$. By the direct sum property the product
splits as $P_A\oplus P_B$. Restrict the square to pairs with one
label in each of these two parts. By
Proposition~\ref{R:pair}, this gives a full-rank product
of $P_A$ and $P_B$. Fix a single graph edge in the second part.
On the remaining three coordinates every box $X\times Y\times Z$
with $X\subseteq E(A),Y\subseteq E(B),Z\subseteq E(N)$ has rank
\[
                       r_A(X)r_B(Y)r_N(Z).
\]
Over a fixed graph edge the resulting restriction is a product
of $A$ with $B$. Rows over a fixed pair of labels are copies of
$N$, and columns over an independent set of $N$ form a direct
sum by the box rank of the full first two sides. By
Lemma~\ref{C:sync} this is a product of some
$J\in\TT(A,B)$ with $N$. The matroid $J$ is connected
by moving along its connected rows and columns.

There are finitely many labelled possibilities for $J$. One
occurs at unbounded depths and hence admits a product with every
$N_n$ by restriction. We have no square requirement on this last
product.
Its rank is $r(A)r(B)\ge4$, so Proposition~\ref{C:geometry}, applied to the
simplification of $J$ in the class of all finite matroids,
gives a division-ring representation of $J$ upon restoration
of parallel labels. Its restrictions
represent $A$ and $B$ over the same ring.
\end{proof}

\begin{lemma}[A finite record of characteristic]\label{C:prime}
Fix a prime $p$. In a projective plane over a field $K$ there
is a finite restriction $S_p(K)$ such that for every division ring $D$
representing it, $\operatorname{char}D=p$ holds if and only if
$\operatorname{char}K=p$.
\end{lemma}
\begin{proof}
Use points in homogeneous coordinates
\[
 O=[0:0:1],\quad I=[1:0:0],\quad J=[0:1:0],
 \quad U=[1:1:1],\quad D_\infty=[1:1:0].
\]
Starting at $A_0=O$, for $0\le i<p$ take
\[
 B_i=(A_iD_\infty)\cap(UI),\qquad A_{i+1}=(B_iJ)\cap(OI).
\]
These expressions use lines determined by distinct points, and
the two lines at each intersection are distinct. Keep all
points so obtained, recording equal points just once. In any
representation over a division ring the first four points can
be normalized to this frame. Indeed send the first three to
the coordinate points, then use an invertible diagonal map on
the left since all three coordinates of the fourth are nonzero.
The point $D_\infty$ is forced by $OU$ and $IJ$. Induction now gives
$A_i=[i:0:1]$ and $B_i=[i+1:1:1]$, where the integers are
central. The relation $A_p=O$ holds exactly in characteristic
$p$. Distinct points in the restriction remain distinct in every
representation, so both the equality and its failure are detected.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{F:headline}]
Only necessity of common coordinates from (ii) remains.
Simplify and discard components of rank at most two temporarily,
which preserves (ii). They can be represented over any infinite
field. At every step of the completion of
Proposition~\ref{C:geometry}, apply Corollary~\ref{F:edgeclass} to the
\emph{whole} current input with a pair of positive overlap in
one component. This keeps the product in the minor-closed square
class. The new point lies in the closure of that component.
Hence its rank stays unchanged and the components remain a
direct sum. The finite-choice argument is made for the entire
extended input. Process all requested pairs successively in all
remaining components, so each finite stage of the simultaneous
construction satisfies (ii).

By the proof of Theorem~\ref{C:width2field}, each completed
component is a full projective geometry over a field $K_i$.
If two such fields have different characteristics, at least one
has positive characteristic $p$. Select finite records from
Lemma~\ref{C:prime} in a plane of each of the two geometries.
Take a common finite stage containing both records, and restrict
to its two entire connected components in question. They satisfy
the hypotheses of Lemma~\ref{C:mixed}. The resulting common
division ring would have to have characteristic both equal and
unequal to $p$. This proves equality of all the characteristics.

For completeness, fields with the same prime field embed in one
field. Take their finite tensor product as commutative algebras
over the prime field. It is nonzero by taking vector-space bases
containing $1$. Modulo a maximal ideal it is a field, and the
unital maps from all the factors are injective. Pass to a rational
function field if necessary to obtain infinitely many points on
a line. If no components of rank at least three were present,
use $\QQ$. Direct sum and restoration of loops and parallel
points finish the proof. For the final assertion use
Lemma~\ref{C:basic} and minor closure of the square class.
\end{proof}

In particular, the
passage to a common characteristic needed no bound on the number
of components or on their ranks.

\section{Prescribed witnesses, gluing and the extent of an edge test}
\label{C:prescribed}

\subsection{Which cores work?}

The proof of Theorem~\ref{C:main} gives a dichotomy for the entire
operation $G\mapsto (G^{[n]})_{n\ge0}$. We first record the graph
fact behind the dichotomy, including a proof to specify exactly which
minor relation is used.

\begin{lemma}\label{C:k4minor}
A finite simple graph has treewidth at most two if and only if it has
no $K_4$ minor.
\end{lemma}
\begin{proof}
Vertex and edge deletion preserve a width bound. For contraction of
an edge $ab$, replace both ends in all bags by a common label. The
two associated subtrees meet and their union is connected. Together
with the clique lower bound this proves necessity.

For sufficiency induct on the number of vertices, starting with at
most three vertices. Disconnected graphs and graphs with a cut
vertex split into smaller graphs meeting in at most one vertex.
Join appropriate decomposition bags to combine the decompositions.
If a 2-connected graph has a separating pair $a,b$, take each
component after deleting $a,b$, put $a,b$ back and add $ab$.
Each such graph is a minor. Indeed every component has neighbours
at both $a$ and $b$, so a path through another component supplies
the added edge. The resulting trees of bags can be joined at bags
containing $a,b$.

Finally a 3-connected graph on at least four vertices has a $K_4$
minor. Choose a vertex $v$. The graph without it has minimum degree
at least two and hence a cycle. A component off that cycle containing
$v$ has at least three neighbours on the cycle, since deleting fewer
would separate it from the rest of the cycle. Contract the component
to one vertex and the cycle to a triangle through three such
neighbours.
\end{proof}

\begin{theorem}[Dichotomy of cores]\label{C:cores}
Let $G$ be any nonempty simple graph with at least one edge. On
finite connected inputs the test consisting of all $G^{[n]}$ is
equivalent to the width-two test of Theorem~\ref{C:main}(ii) if
$\Ctw G\le2$, and to division-ring representability otherwise.
\end{theorem}
\begin{proof}
In the first case all expansions have width at most two, and the
descendants of any one edge include $K_2^{[n]}$. In the second case
take branch sets for a $K_4$ minor in $G$. Select one edge between
each two branch sets, retain all descendants of those six edges and
retain a spanning tree in each branch set. Delete everything else
and contract the trees. This gives $K_4^{[n]}$ because the fresh
vertices belonging to distinct initial edges are disjoint. Apply
Lemma~\ref{C:basic} in the direction from the larger test to its
minor, and use incidence representations for sufficiency.
\end{proof}

In particular a fixed graph containing a $K_4$ minor can replace the
tetrahedron in the construction. The whole family retains a
bounded number of mutually vertex-disjoint $K_4$ minors. Indeed every
such minor must touch the original vertex set, since deleting it
leaves only graphs of width at most two.

\begin{corollary}[Sparse tests]\label{C:sparse}
For any prescribed sequence of positive integers $g_n$ there is
a testing sequence of simple planar bipartite graphs of maximum
degree three, treewidth exactly three and girth at least $g_n$ at
index $n$.
\end{corollary}
\begin{proof}
The network replacing an original edge is a two-terminal
series-parallel network. Such a network is formed from edges by
joining terminals in series or identifying the corresponding
terminals in parallel. Recursively replace it by a two-terminal
network with terminal degrees one and other degrees at most three
that has the given network as a minor respecting terminals. Keep
a leaf edge, and combine two modified networks in series without
further changes. At a parallel composition first combine them in
parallel and then add one new pendant edge at each common terminal.
Use the new leaves as terminals. Contracting the two pendant edges
recovers the required terminal identifications.

Draw the six resulting networks in narrow strips around the edges
of a planar tetrahedron. Series and parallel composition allow both
terminals on the outer face by induction. Each network has a
decomposition of width two with a bag containing both terminals.
For series use a new bag containing the two ends and the junction,
attached to the corresponding bags of the two pieces. For parallel
join the two terminal bags. Attach these decompositions to a central
bag of the four original vertices. Finally subdivide each edge into
a path of the same even length at least $\max(2,g_n)$. This removes
parallel edges and gives the bipartition by alternating colours
with all old vertices in one part. Subdivision preserves the width
bound by attaching three-vertex bags along the path. The $K_4$
minor forces equality. The original tests are minors of these
graphs, which is the direction required for necessity.
\end{proof}

\begin{corollary}[Graphic characterization of modular extendability]
\label{C:bglclass}
For any finite matroid, full modular extendability in the sense of
B\'erczi et al.\ \cite{BGL} is equivalent to passing all graphs of
treewidth at most two. It is also equivalent to passing all
$K_2^{[n]}$.
\end{corollary}
\begin{proof}
By \cite[Theorem~3.3]{BGL}, full modular extendability is equivalent to
every component being of rank three or representable over a division
ring. Products distribute over direct sums of components by the box
ranks. Apply Theorem~\ref{C:main}(ii) on each component.
\end{proof}

Theorem~1.3 of \cite{BGL} supplies a freest product for rank-three
inputs with each uniform matroid. Corollary~6.7 of that paper gives existence with
each uniform factor for all fully modular extendable matroids.
The graph factors here may contain many overlapping circuits.
One direction of Corollary~\ref{C:bglclass} comes from modular
amalgamation, the other from synchronizing the newly constructed
points over all edges.

\subsection{A forced series reduction}

For a matroid $N$ write $r_N(X\mid Y)=r_N(X\cup Y)-r_N(Y)$.
Call two flats $X,Y$ of a matroid a modular pair if they satisfy
\eqref{C:mod}. The next equality handles a specified witness, even
when no product on a graph with extra edges is known.

\begin{lemma}[Removing a series pair]\label{C:series}
Suppose $u,v$ form a two-element cocircuit of $N$ and
$P\in\Cprod(M,N)$. Let $U$ be the union of all columns other than
$E_u,E_v$. For $Z\subseteq U$ and a modular pair of flats $X,Y$
of $M$, put $F=X\cap Y$. Then
\begin{equation}\label{C:serieseq}
 r_P(Z\cup X_u\cup Y_v)
 =r_M(X\cup Y)+r_{P/E_u}(Z\cup F_v).
\end{equation}
\end{lemma}
\begin{proof}
In $N$ the complement of $\{u,v\}$ is a hyperplane. Thus $E_u$
is skew to $U$, and in $P/U$ the two columns are parallel
label by label. Select a basis of $F$ and extend it to one of $Y$
using $J$. By modularity $J$ extends $X$ to span $X\cup Y$ with
full rank increment. Thus $J_v$ contributes $|J|$ even over
$U\cup X_u\cup F_v$, hence also over $Z\cup X_u\cup F_v$.
Similarly a set $K$ extending a basis of $X$ to a basis of $M$
contributes $|K|$ on $u$ over $U\cup X_u\cup F_v$. Therefore
\begin{align*}
 r_P(Z\cup X_u\cup Y_v)
 &=r_P(Z\cup X_u\cup F_v)+|J|\\
 &=r_P(Z\cup E_u\cup F_v)-|K|+|J|.
\end{align*}
Subtract the rank of the contracted column to get
\eqref{C:serieseq}. The argument includes a parallel pair that
itself forms a component.
\end{proof}

\begin{theorem}[Uniqueness on width two]\label{C:unique}
For a modular geometry $L$ and a graph $G$ of treewidth at most
two, the labelled product of $L$ with $\Ccyc(G)$ is unique.
The entire rank table is determined by modular meets, joins and
single-column ranks.
\end{theorem}
\begin{proof}
Existence follows from Lemma~\ref{C:amalgam} and
Proposition~\ref{C:all2}, retaining all points. To compute a
rank, close the selected label set separately in each column.
Delete loops and merge parallel edges, taking the join of their
label sets by row parallelism. A bridge contributes the rank of
its chosen labels as a direct summand. Ignore isolated vertices.
Every remaining nonempty simple graph of width two or less has a
vertex of degree at most two by the leaf-bag argument, and the
absence of bridges makes the degree two. Its two incident edges
form a cocircuit. Apply Lemma~\ref{C:series} and contract the first
edge. By Lemma~\ref{C:basic} the remaining product belongs to the
contracted graph, whose treewidth is still at most two. Induction
on the number of edges now forces the answer. All calculations for
infinite $L$ use finite bases of flats.
\end{proof}

Uniqueness on an incomplete set of points is more delicate.
Different completions can induce different products. On a triangle
with columns $u,v,w$ the modular formula gives, for arbitrary
label sets $A,B,C$ in a restriction of $L$,
\begin{equation}\label{C:triplift}
 r(A_u\cup B_v\cup C_w)
 =r(A)+r(B)+r(C)
 -r_L(\cl_L A\cap\cl_L B\cap\cl_L C).
\end{equation}
Thus the product retains some of the intersections that occur
outside the displayed configuration.

\begin{example}[The smallest ambiguity on a triangle]\label{C:six}
Take the six rational points $(1,t,t^2)^{\mathsf T}$ with parameters
$(-1,1),(-2,2),(-3,3)$ grouped in pairs. In a second list change
only the last parameter from $3$ to $4$. Vandermonde determinants
give $U_{3,6}$ in both cases. The line through parameters $a,b$
has equation $abX-(a+b)Y+Z=0$. The first two chords meet in
$[0:1:0]$, on the third chord exactly in the first list. Thus the
rank in \eqref{C:triplift}, using one pair per column, is five
and six respectively. Both products extend through every depth by
using their respective rational representations.

For comparison, every matroid on at most five elements admits at
most one product with a triangle. It suffices that among every
three flats two form a modular pair. Permute the columns to put
that pair first, use \eqref{C:serieseq}, and observe that the
remaining graph consists of parallel edges. To check the sufficient
condition, simplify first. Ranks at most two and free matroids are
modular. In rank three a nonmodular pair has to consist of two
disjoint lines, so three mutually nonmodular flats require six
points. At rank four with five points there is a unique circuit
and all other elements are coloops. In the circuit summand
$U_{d-1,d}$ a nonmodular pair of proper flats must cover the
ground set. The complements have size at least two and are disjoint.
Three mutually nonmodular flats again need at least six points.
\end{example}

Order the labelled products by inclusion of their families of
independent sets. Example~\ref{C:six} leaves open the existence
of a greatest product in this weak order.
Existence of a greatest one here follows from
\cite[Theorem~1.3]{BGL}. At higher rank Huang, Wang
and Wang~\cite[Theorem~1.1]{HWW}
give rank-$r$ examples for every $r\ge14$ where the product
poset with a triangle has at least two connected components.
Theorem~\ref{C:unique} requires the full modular geometry.

\subsection{When a chosen product survives every depth}

The admissibility of an input matroid quantifies over all possible
witnesses. One can prescribe the full labelled product on the
initial graph. Call $P\in\Cprod(M,\Ccyc(G))$ \emph{extendible through
all depths} if at each depth a product exists whose restriction
to the initial columns is $P$.

\begin{theorem}[Criterion for a prescribed product]\label{C:fixed}
Let $M$ be simple, connected and of rank at least three. Suppose
$G$ has treewidth at most two and $\Ccyc(G)$ is nonempty, connected
and loopless. A specified product $P$ is extendible through all
depths if and only if there is a countable projective geometry $L$
of the same rank containing $M$ such that the unique product of
$L$ with $\Ccyc(G)$ restricts to $P$. In rank three the geometry
can be a non-Desarguesian plane.
\end{theorem}
\begin{proof}
For necessity repeat the proof of Proposition~\ref{C:geometry} with
a prescribed product at each stage. Theorem~\ref{C:edge} preserves
the old restriction even on the graph before the final restriction
to $G$. There are finitely many choices of the extended matroid
\emph{together with} its extended product on the fixed $G$. Thus
one choice works at unbounded depths and its product extends the
previous one. Simplification discards a newly parallel point
without changing the old product. The increasing union of these
products is well defined because the restrictions agree. All ranks
are bounded by $r(M)r(\Ccyc(G))$, and \eqref{C:box} holds on finite
sets and hence by finite bases on all sets. The limiting geometry
is the one produced in Proposition~\ref{C:geometry}. Apply
Theorem~\ref{C:unique}.

Conversely form the product over $L$ on each expanded graph.
The restriction to $G$ is the unique product there. Restriction
to $M$ therefore has exactly the prescribed ranks.
\end{proof}

The proof gives a compatible chain in the affirmative case.
More generally any nonempty finite choice sets of products at all
depths with restriction maps to earlier depths have a compatible
branch. At each stage keep a choice having descendants at unbounded
depth, which exists by finite branching. The maps need not be
surjective.

\begin{corollary}[Coordinates for a prescribed product]\label{C:coord}
Under the hypotheses of Theorem~\ref{C:fixed}, if $r(M)\ge4$ then
$P$ is extendible through all depths precisely when it comes from
a single division-ring representation of $M$ multiplied by the
incidence columns of $G$.
\end{corollary}
\begin{proof}
A coordinatization of $L$ gives a product by the incidence
construction. Uniqueness on $L$ identifies it with the given
extension. Conversely the same matrix for $M$ works at every
depth.
\end{proof}

\subsection{A precise gluing condition}

Suppose $G_1,G_2$ have just an edge $e$ and its two endpoints in
common, with $e$ a nonloop. Specify products $P_i$ of $M$ on
$G_i$. They agree on $E_e$.

\begin{proposition}[Gluing along an edge]\label{C:exactglue}
A product on $G_1\cup G_2$ inducing the two specified products
exists exactly when their common-column amalgam can have rank
$r(P_1)+r(P_2)-r(M)$. For a modular $M$ this condition is automatic.
For arbitrary $M$, if the product exists and the common edge is
deleted, its restriction gives a product on the graph obtained by
deleting the edge.
\end{proposition}
\begin{proof}
The graphic rank of the union is the sum of the ranks minus one.
This proves necessity and gives the upper bound for any amalgam.
In an amalgam attaining it, every row has all original graphic
circuit closures. A circuit using edges on both sides consists
of two paths joining the common endpoints, one in each graph.
Each path spans $e$, and $e$ together with the other edges of
a path spans any one of its edges. This proves all required row
closures. Take a spanning forest on each side containing $e$.
Their union is a spanning forest in the full graph. Its columns
span the amalgam and their total individual ranks add to its rank,
so they form a direct sum. Each nonloop row thus has full rank.
Use Lemma~\ref{C:basic} and, for the modular case,
Lemma~\ref{C:amalgam}. The amalgamation formula uses only
modularity of the lattice of flats. It also applies to common
restrictions with parallel elements and loops. The deletion
assertion is restriction.
\end{proof}

In particular \eqref{C:glue} is a sufficient construction under
modularity of the common restriction. This criterion refers to
prescribed products. For an unspecified product after deleting
$e$, the existence of an amalgam before deletion is only a
sufficient condition.

\subsection{What the quantifiers exclude}

The connectedness condition on the input has a simple exact
explanation. For $M=\bigoplus_i M_i$, the rectangles
$E(M_i)\times E(N)$ in any product are rank additive by
\eqref{C:box}. Conversely the direct sum of products on the
components is a product of $M$. Hence passing all tests in
Theorem~\ref{C:main}(i) for arbitrary $M$ means that each component
has a representation over its own division ring. The Fano and
non-Fano planes, taken in direct sum, illustrate why a common
division ring cannot be inferred without the symmetric-square coupling
of Theorem~\ref{F:headline}. Their respective characteristics
must equal two and differ from two, by normalizing the four frame
points and checking the three pairwise sums as in \cite[Section~4]{Sprev}.

No finite subfamily suffices for the division-ring test.
The proof of \cite[Proposition~4.4]{Sprev} uses the undecidability
theorem of K\"uhne, Pendavingh and Yashfe~\cite[Theorem~4.1 and
Lemma~4.2]{KPY}. The connected rank-three form of that theorem
is recorded explicitly in \cite[Proposition~2.7]{BGL}.
The same argument yields the following consequence.

\begin{corollary}\label{C:nodepth}
No computable function of the ground-set size bounds the first
failing depth of $K_4^{[n]}$ on inputs that fail, even among
simple 3-connected rank-three matroids.
\end{corollary}
\begin{proof}
A bound would give a decision procedure by enumerating finite
rank tables at that depth and checking \eqref{C:box}. Failure
persists by restriction. The rank-three reduction cited above
applies after simplification. A simple rank-three input failing
3-connectivity is covered by two lines and can be represented over
$\QQ$ by marking the required points on two rational lines, with
their intersection marked only when prescribed. This leaves
undecidability on the stated subclass.
\end{proof}

\section{Relative tests and the cost of prescribing target rank}
\label{C:relative}

\subsection{Two different width requirements}

Theorem~\ref{C:main} detects the existence of coordinates. The
relative version of \cite[Theorem~B]{Sprev} asks for a division ring whose
\emph{entire} class of finite representations is contained in a
given minor-closed class. These requirements have different answers
for bounded treewidth. We give a quantitative distinction.

Write $\Ccomplete_s=\Ccyc(K_{s+1})$ for the cycle matroid of the complete graph on $s+1$ vertices. For a division ring $D$ let $\Rep(D)$ denote the class of all
finite matroids representable over $D$. For a family $\mathcal B$
of finite matroids, say that a graph
$G$ certifies the implication from $M$ to $\mathcal B$ if every
member of $\Cprod(M,\Ccyc(G))$ contains some member of
$\mathcal B$ as a minor. As in \cite[Theorem~4.3]{Sprev}, the implication
means that every division ring representing $M$ represents some
member of $\mathcal B$. The family may be empty or infinite.
A certificate is sufficient for the implication, since a
representation of $M$ gives a represented product, whose minors
are representable over the same ring.

\begin{theorem}[Width for rank-bounded targets]\label{C:relativewidth}
Fix $h\ge3$. There is a single sequence of graphs of treewidth at
most $4(h-1)-1$ with the following property. For every finite
connected $M$ of rank at least two and every family $\mathcal B$
of finite matroids of ranks at most $h$, the implication from $M$
to $\mathcal B$ holds if and only if some graph in the sequence
certifies it. If $r(M)\ge h$, the single-sheet sequence
$K_4^{[n]}$ already suffices.

Conversely, if a family of graphs of treewidth at most $w$ can
supply such certificates even just for $M=U_{2,3}$ and
$\mathcal B=\{\Ccomplete_h\}$, then
\begin{equation}\label{C:wlower}
 2(w+1)\ \ge\ \frac{\sqrt{1+4h(h+1)/3}-1}{2}.
\end{equation}
Thus the least uniform width for rank-$h$ implications has order
$h$.
\end{theorem}

\subsection{What survives inside a minor-closed class}

Fix a minor-closed class $\mathcal C$. Call a matroid admissible
in $\mathcal C$ if some product with $\Ccyc(K_4^{[n]})$ belongs
to $\mathcal C$ at every depth $n$. Let $\Rep_{\le a}(D)$ denote
all finite rank-at-most-$a$ matroids representable over $D$.

\begin{proposition}[The same-rank conclusion]\label{C:samerank}
Suppose $M$ is connected of rank $a\ge3$ and admissible in
$\mathcal C$. There is an at most countable division ring $D$
such that
\[
                  M\in\Rep(D),\qquad \Rep_{\le a}(D)\subseteq\mathcal C.
\]
\end{proposition}
\begin{proof}
Applying Proposition~\ref{C:geometry} with core $G=K_4$ in the
minor-closed class $\mathcal C$ gives the completion chain with all
stages admissible in $\mathcal C$, beginning with the
simplification of $M$. In the plane apply Corollary~\ref{C:plane}.
The resulting point set is the full projectivization of a
dimension-$a$ space over a division ring $D$. The ring $D$ injects into any projective line, so it is at most
countable.
Restoring parallel elements represents $M$.

For the class inclusion take a finite list of vectors in this
space. Any representation of rank at most $a$ can be put in this
form by taking a basis of its span and padding coordinates by
zeros.
All the distinct nonzero directions lie in one finite stage $L$.
Use two disjoint edges of the original tetrahedron. Each supports
a book of $n$ triangles at depth $n$, one page added per round.
Restrict the graph to these two books. In the first book contract
one arm in each page to obtain $n+1$ parallel nonloop edges. In
the second contract the spine and one arm per page, leaving one
loop per page. Lemma~\ref{C:basic} implements these operations in
a product with $L$ in $\mathcal C$. Each label of $L$ now gives
$n+1$ parallel nonloops and $n$ loops, so a sufficiently large
$n$ followed by restriction gives precisely the prescribed list.
\end{proof}

\begin{remark}
The two disjoint books supply multiplicities without raising the
rank of the completed geometry. The first book alone cannot supply
a loop by contracting a path between its spine endpoints without
also collapsing the parallel copies.
\end{remark}

\subsection{A rank increase paid for only once}

Let $G$ be a connected graph with a chosen root $o$. Construct
$G(\ell)$ by taking $\ell$ copies of $G$ and identifying just
their roots. For every nonroot vertex $v$ and $i>1$ add the
edge $v_1v_i$ between copies of $v$. We call these edges vertical.
For an integer $\ell\ge1$ let
\[
                     H_{\ell,n}=(K_4^{[n]})(\ell)
\]
with the same original vertex as root at every depth. A decomposition
of $G$ of width $w$ gives one of $G(\ell)$ of width at most
$\ell(w+1)-1$, by putting all copies of every vertex into the
bags that originally contained it. In particular
$\Ctw H_{\ell,n}\le4\ell-1$.

\begin{lemma}[Amalgamating copies of the input]\label{C:sheets}
Let $M$ be connected of rank $r\ge2$, and fix $e\in E(M)$.
Suppose $G$ is connected with at least one edge and $\Ccyc(G)$
is connected and loopless. Every product of $M$ with
$\Ccyc(G(\ell))$ has a minor in $\Cprod(L,\Ccyc(G))$ where $L$
is connected, contains $M$ as a restriction and has rank
\[
                         a=1+\ell(r-1).
\]
One can choose the ground set of $L$ to be
$E(M)\times\{1,\ldots,\ell\}$, independently of $G$.
\end{lemma}
\begin{proof}
Write $d=|V(G)|-1$. The product has rank $\ell dr$. Contract
only the positions labelled $e$ on vertical edges, then delete
all remaining vertical positions. These edges form a forest
of size $(\ell-1)d$, so this contraction costs precisely that
rank. The sheet columns already spanned the product, by the row
conditions and connectivity of each sheet. Thus the remaining
rank is $da$.

Index the remaining rows by $(x,i)$ for $x\in E(M)$ in sheet $i$.
The row of $e$ in the original product is graphic. Contracting
its vertical edges identifies all copies of each vertex, so its
sheet restrictions are copies of $\Ccyc(G)$ with corresponding
edges parallel across sheets. This also holds for any label
parallel to $e$. For any other label $x$ the full $x$ row is
skew to the $e$ row before contraction. Its sheet restrictions
therefore also retain the required graphic ranks. At each edge
of $G$ and within one sheet the column restriction is still $M$.
Indeed a single sheet edge together with all vertical edges
forms a forest, so even the full vertical columns are skew to
that column.

Group the $\ell$ columns over each edge of $G$. A group has rank
at most $a$ since it is made of $\ell$ rank-$r$ copies with
the $e$ labels parallel. The groups over any spanning tree span
everything by the rows. Their number is $d$, and the full rank
is $da$, so each group attains rank $a$ and these groups form
a direct sum. Every forest extends to a spanning tree. Apply
Lemma~\ref{C:sync} to obtain the common restriction $L$ and the
desired product. Finally $L$ is connected since its copies of
$M$ are connected and their $e$ labels are parallel.
\end{proof}

This construction does not use any uniqueness of an amalgam
along $e$. It suffices to have finitely many possible labelled
matroids for a fixed number of sheets.

\begin{proposition}[Truncated relative test]\label{C:truncated}
Let $M$ be connected of rank $r\ge2$, let $\ell\ge1$ and put
$a=1+\ell(r-1)\ge3$. If for every $n$ there is a product with
$\Ccyc(H_{\ell,n})$ in $\mathcal C$, then some at most countable
division ring $D$ represents $M$ and satisfies
$\Rep_{\le a}(D)\subseteq\mathcal C$.
\end{proposition}
\begin{proof}
Use Lemma~\ref{C:sheets} at each depth. One of the finitely many
possible $L$ occurs for unbounded depths. Restriction to earlier
depths keeps the product in $\mathcal C$, so this $L$ is admissible
there. Apply Proposition~\ref{C:samerank} to $L$ and then restrict
its representation to $M$.
\end{proof}

\begin{proof}[Upper bound in Theorem~\ref{C:relativewidth}]
Take $\mathcal C$ to be the class of finite matroids having no
minor in $\mathcal B$, and take $\ell=h-1$. Suppose the implication
holds. Failure of every certificate in the family $(H_{\ell,n})_{n\ge 0}$
gives the hypotheses of Proposition~\ref{C:truncated}. The resulting
ring $D$ represents $M$. Any member of $\mathcal B$
represented by this ring would belong to $\Rep_{\le a}(D)$
since $a\ge h$, and hence would lie in the class excluding itself
as a minor. This contradicts the implication. The converse was
proved before the theorem. For $r\ge h$ use $\ell=1$.
More precisely for any fixed $r\ge2$ the choice
$\ell=\lceil(h-1)/(r-1)\rceil$ suffices.
\end{proof}

As with the unrestricted certificate in \cite[Section~4]{Sprev},
any positive implication now has a finite witnessing subfamily. At one certifying
graph there are only finitely many products, so keep one member
of $\mathcal B$ for each. The finite witnessing subfamily can be
empty.

\subsection{Why the rank parameter cannot be suppressed}

For a matroid $N$ on $T$ put
$\lambda_N(X)=r_N(X)+r_N(T-X)-r(N)$. Use the convention that the
width of a branch decomposition is the maximum value of
$\lambda_N$ on its edge cuts, without the often added one. Such
a decomposition is a tree of maximum degree three whose leaves
are indexed by $T$. Removing an edge partitions the leaves. Write
$\beta(N)$ for the least width, taking it to be zero for at most
one element.

\begin{lemma}[Width of an abstract product]\label{C:beta}
For a nonempty product $P\in\Cprod(M,N)$ with both factors of
positive rank,
\[
 \max(\beta(M),\beta(N))\le\beta(P)
 \le r(M)\max(1,\beta(N)).
\]
Also $\beta(\Ccyc(G))\le\Ctw G+1$ for any nonempty graph $G$.
\end{lemma}
\begin{proof}
First $\beta$ is minor monotone. For deletion of $x$ and any
partition of the other labels, its connectivity after deletion
is at most the old connectivity with $x$ allocated to either
side. Indeed the loss of rank of that side is at least the loss
of total rank. For contraction subtract $r(x)$ from the ranks
after adjoining $x$ to both sides and to the whole set. The
increase from adjoining it to the side that did not have it is
at most $r(x)$. Prune the deleted leaf and suppress degree-two
vertices. This gives the assertion, and the two nonloop fibres
give the lower bound.

For the upper bound replace each leaf for an element of $N$
by a small binary tree of the labels in its column. A cut
between complete columns has connectivity exactly $r(M)$ times
that in $N$ by \eqref{C:box}. A cut inside one column has a
side of rank at most $r(M)$. The single-column case also follows
directly.

For the graph assertion, assign each edge to a bag containing its
ends in a tree decomposition. Attach a leaf there for that edge.
At a vertex of high degree replace the bag by a binary tree of
copies of itself, and prune parts with no assigned leaves.
Across each resulting cut, vertices incident to edges of both
sides belong to a common bag, by connectedness of their bag
subtrees. In the usual incidence representation the intersection
of the spans on the two sides is supported on these vertices.
Hence its dimension, the connectivity, is at most the bag size.
\end{proof}

\begin{lemma}[A large cut of a clique]\label{C:clique}
For $h\ge2$,
\[
 \beta(\Ccomplete_h)\ge\frac{\sqrt{1+4h(h+1)/3}-1}{2}.
\]
\end{lemma}
\begin{proof}
A subcubic tree with $m\ge3$ leaves has an edge with at least
$m/3$ leaves on each side. To see this, walk towards any component
of more than half the leaves until none exists. The largest
component there contains at least a third of the leaves and at
most half. Apply this to $m=\binom{h+1}{2}$. In a partition of
the edges of a complete graph at least one colour spans a
connected graph, since if a colour is disconnected the other
contains all edges between its components. The connectivity
therefore equals the rank $a$ of the other colour. A simple
graph of rank $a$ has at most $\binom{a+1}{2}$ edges by summing
over components. Thus $a(a+1)\ge h(h+1)/3$.
\end{proof}

\begin{proof}[Lower bound in Theorem~\ref{C:relativewidth}]
Every division ring represents both the triangle and the target
clique, and products of the triangle with every graph exist.
If $G$ certifies this implication then any such product contains
$\Ccomplete_h$ as a minor. Lemmas~\ref{C:beta} and~\ref{C:clique}
give \eqref{C:wlower}.
\end{proof}

\begin{corollary}[The unrestricted relative problem]\label{C:relativeclass}
For a family of finite simple graphs the following are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Its treewidth is unbounded.
\item For every connected $M$ of rank at least two and every
minor-closed class $\mathcal C$, the existence for each graph
of a product in $\mathcal C$ implies that some $D$ satisfies
$M\in\Rep(D)\subseteq\mathcal C$.
\item The family supplies a certificate for every valid implication
on such $M$ with a single finite target.
\end{enumerate}
\end{corollary}
\begin{proof}
The implication (i) to (ii) is \cite[Theorem~B and
Corollary~4.2]{Sprev}, using the excluded grid theorem of
Robertson and Seymour~\cite{RS}. For (ii) to (iii) use the
class excluding the specified target. If treewidth were bounded,
the triangle and a large enough clique contradict (iii) by
Theorem~\ref{C:relativewidth}.
\end{proof}

For instance at width $w$ use the class of matroids with
$\beta\le2(w+1)$. Every triangle product passes the class
condition. No division ring has all its finite representations in
that class. This identifies the obstruction even for an input
with a representation over every field.

\subsection{Detecting fields by changing the minor-closed class}\label{F:variants}

We next apply Propositions~\ref{C:samerank} and~\ref{C:truncated} and
Lemmas~\ref{C:beta} and~\ref{C:clique} to compare
Theorem~\ref{F:headline} with related bounded-width tests in
minor-closed classes. Here passing on a graph sequence in a class
$\mathcal C$ means that there is a product in $\mathcal C$ at each
depth.

For the expanded tetrahedron $K_4^{[n]}$, the proof of
Proposition~\ref{C:samerank} gives the following extra information: a
connected input of rank $r\ge3$ passing on $(K_4^{[n]})$ in a
minor-closed class $\mathcal C$ embeds, after simplification, into a
full rank-$r$ projective geometry over a division ring, exhausted by
finite stages passing in $\mathcal C$ on $(K_4^{[n]})$. In rank three
one needs the tetrahedron to impose the Desargues incidences used by
that proposition.

\begin{theorem}[Detecting fields at width three]\label{C:fields}
For a minor-closed class $\mathcal C$, the test by products in
$\mathcal C$ on all $K_4^{[n]}$ recognizes field representability
on connected inputs if and only if $\mathcal C$ contains all
field-representable matroids and the test fails on the non-Pappus
matroid.
\end{theorem}
\begin{proof}
Failure on the non-Pappus matroid is necessary by Pappus'
theorem.
Every connected field-representable matroid must belong to
$\mathcal C$ by restricting a passing product to one column.
Every finite matroid represented over a field is a minor of a
connected field-representable matroid. For instance take a representing list
$(v_i)$, including its zero columns. Adjoin fresh coordinate
vectors $u_i,w_i$ for each index, and take the list of columns
$v_i+u_i+w_i$ together with an extended basis containing all
$u_i,w_i$ and the sum of the extended basis. Use ambient
dimension at least two. The basis and the sum form a spanning circuit, so the whole
nonloop configuration is connected. Contracting the fresh
coordinates and restricting recovers the desired list.

Conversely, for a passing input of rank at least three, the
completion in the proof of Proposition~\ref{C:samerank}
is a full projective geometry over a division ring.
If this ring were noncommutative, a plane would contain the
non-Pappus matroid by \cite[Theorem~C(i)]{Sprev}.
This configuration belongs to a finite stage that still passes
in the same class on the same sequence. Restriction would give
a passing product at every depth on the non-Pappus matroid,
contrary to hypothesis. Inputs of smaller rank are always
field-representable. For a
field-representable input all incidence products over that
field belong to $\mathcal C$ by hypothesis.
\end{proof}

\begin{corollary}\label{C:square}
A connected matroid is field-representable if and only if at
every depth some product with $\Ccyc(K_4^{[n]})$ admits an ordinary
full-rank symmetric square.
\end{corollary}
\begin{proof}
By Lemma~\ref{lem:symminor} the class admitting a square is
minor-closed. It contains all field-representable matroids
and excludes the non-Pappus matroid by Lemma~\ref{C:pappus}. Exclusion forces failure since
a column is a restriction.
\end{proof}

\subsection{Controlling the field size and comparison with unbounded width}

Recall the $\ell$-sheet graphs $H_{\ell,n}=(K_4^{[n]})(\ell)$
defined earlier in this section. By Proposition~\ref{C:truncated}, if a
connected input of rank $r\ge2$ passes on $(H_{\ell,n})$ in a
minor-closed class $\mathcal C$ and $a=1+\ell(r-1)\ge3$, then some
division ring represents the input and all finite matroids of rank at
most $a$ representable over that ring belong to $\mathcal C$.

\begin{corollary}[Bounded field size]\label{C:smallfield}
For $\ell_0\ge2$ and connected $M$ of rank at least two, the
following are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $M$ is representable over a finite field of size at most
$\ell_0$.
\item For every $n$ a product of $M$ with $\Ccyc(H_{2,n})$ exists
with no $U_{2,\ell_0+2}$ minor.
\end{enumerate}
For rank at least three one may use $H_{1,n}$ throughout.
\end{corollary}
\begin{proof}
Part (i) gives the required incidence products. Apply
the relative test just stated to the exclusion class for
the converse. A projective line over the resulting division ring
has at most $\ell_0+1$ points. Thus the ring is finite and hence
a field by Wedderburn's theorem, as in \cite[Section~3]{Sprev}.
\end{proof}

The branch-width parameter $\beta$ from Lemmas~\ref{C:beta}
and~\ref{C:clique} separates Theorem~\ref{C:fields} from the
unbounded-treewidth test of \cite[Section~7]{Sprev}. For example, let
$\mathcal C$ be the union of field-representable matroids and those
with $\beta\le12$. By Lemma~\ref{C:beta}, every product $P$ of $M$
with a graph $G$ satisfies $\beta(P)\le r(M)\max(1,\beta(\Ccyc(G)))$
and $\beta(\Ccyc(G))\le\Ctw G+1$. Since the non-Pappus matroid has
rank three, all its products with the expanded tetrahedra $K_4^{[n]}$
belong to $\mathcal C$. These products exist because the non-Pappus
matroid has a division-ring representation. Yet for any
noncommutative division ring, a direct sum of the non-Pappus matroid
and a sufficiently large clique is representable over that ring and
falls outside $\mathcal C$ by Lemma~\ref{C:clique}. Thus by
\cite[Theorem~B]{Sprev} the unbounded-treewidth test in this class
detects fields, whereas the width-three test does not.

\section{How much rank must a planar product spend?}
\label{C:lower}

\subsection{The quantitative problem}

As in Section~\ref{C:relative}, write $\Ccomplete_s=\Ccyc(K_{s+1})$, and let $\Cgrid_k$ be the
cycle matroid of the square grid with $k$ vertices on each side.
By \cite[Theorem~4.1]{Sprev}, for a simple
coloopless matroid of rank $r>0$ on $m$ elements, taking
$k=(2m+4)s+2$ forces a minor in $\Cprod(M,\Ccomplete_s)$ in every
member of $\Cprod(M,\Cgrid_k)$. In the first paragraph of its
final questions \cite{Sprev} asks if the dependence on $m$ can be removed.

There are two readings. A bound in terms of $s$ alone is impossible.
A bound independent of $m$ at fixed rank is possible and can be
made optimal in its order of growth. Let $k_*(r,s)$ be the least
integer $k$ which works simultaneously for every finite simple
coloopless rank-$r$ matroid in the preceding minor assertion. Take
$r\ge2$ so that this class is nonempty. The assertion quantifies
over all products, including the possibility that there are none
for a particular input. Our lower bounds use examples for which
products always exist.

\begin{theorem}[Worst-case grid size]\label{C:gridthm}
For $r\ge2$ and $s\ge4$,
\begin{equation}\label{C:gridbounds}
 1+r\left\lceil\frac{(s-2)(s-3)}{6}\right\rceil
 \ \le\ k_*(r,s)^2,
 \qquad
 k_*(r,s)\ \le\ (4\sqrt{2r}+21)s+2 .
\end{equation}
In particular $k_*(r,s)=\Theta(s\sqrt r)$ with absolute constants.
For fixed $m\ge3$ the worst case over simple coloopless matroids
on $m$ elements has order $s\sqrt m$.
\end{theorem}

We prove the lower bound in this section and give the construction
in Section~\ref{C:upper}. The two bounds use different features of
the same rectangular rank requirement. The lower bound permits
arbitrary deletions, contractions and relabellings in the product.
The upper bound will keep entire columns for the desired output.

\subsection{A rank inequality for partitions}

A quotient $Q$ of a matroid $D$ on the same labels means here that
$\cl_D X\subseteq\cl_Q X$ for every $X$. In particular $r_Q(X)\le
r_D(X)$, and equality on the whole set implies equality everywhere.
For the last assertion use a basis of $X$ in $D$ extended to a
basis of $D$, or telescope the rank increments in an order starting
with $X$. A contraction on additional labels induces a quotient on
the labels retained. A direct sum of restrictions of a matroid on a
partition of its ground set has the original matroid as quotient.

Let $\mathcal D$ be a class closed under minors and finite direct
sums, containing the one-element free matroid. Define
\[
 \Cdefect_{\mathcal D}(Q)=\min\{r(D)-r(Q):
              D\in\mathcal D,\ Q\text{ is a quotient of }D\}.
\]
The free matroid supplies a candidate. This nonnegative integer
vanishes exactly on $\mathcal D$. For a partition
$\mathcal B=(B_1,\ldots,B_b)$ of $E(P)$ put
\[
 \Lambda_P(\mathcal B)=\sum_{j=1}^b r_P(B_j)-r(P).
\]
For any $Z\subseteq E(P)$ the analogous expression
$\Lambda(Z)=\sum_j r_P(B_j\cap Z)-r_P(Z)$ is increasing in $Z$.
When a single element is added its rank increment in its own block
dominates its rank increment over all blocks.

\begin{theorem}[Rank loss under arbitrary minors]\label{C:budget}
Suppose $P|B_j\in\mathcal D$ for every block. If a minor of $P$
is isomorphic to a direct sum $Q_1\oplus\cdots\oplus Q_t$, then
\begin{equation}\label{C:loss}
 \sum_{i=1}^t\Cdefect_{\mathcal D}(Q_i)\le\Lambda_P(\mathcal B).
\end{equation}
No alignment of the summands with the partition is required.
\end{theorem}

\begin{proof}
Pull the summands back to disjoint surviving label sets $T_i$,
write $T=\bigcup_i T_i$ and let $A$ be the contracted set.
Thus $(P/A)|T=\bigoplus_i Q_i$. With $R_{ij}=T_i\cap B_j$,
put $A_j=A\cap B_j$ and $T^j=T\cap B_j$. Form
\[
 D_{ij}=\bigl((P|B_j)/(A_j\cup(T^j-R_{ij}))\bigr)|R_{ij},
 \qquad D_i=\bigoplus_j D_{ij}.
\]
Each $D_i$ belongs to $\mathcal D$. Contracting all of
$A\cup(T-T_i)$ in $P$ already contracts the sets specified in
each $D_{ij}$. Its restriction to $T_i$ is exactly $Q_i$ by the
direct sum assumption. Thus every spanning relation of a piece
$D_{ij}$ survives there. It follows that $Q_i$ is a quotient of
$D_i$.

For each $j$ the sum of the conditional ranks of the separate
pieces over all other pieces is at most the joint rank over $A_j$.
Indeed insert the pieces in order and apply diminishing returns to
each term. Consequently
\begin{align*}
 \sum_i r(D_i)
 &\le\sum_j\bigl(r_P(A_j\cup T^j)-r_P(A_j)\bigr)\\
 &=r_P(T\mid A)+\Lambda(A\cup T)-\Lambda(A)\\
 &\le\sum_i r(Q_i)+\Lambda_P(\mathcal B).
\end{align*}
Subtract the ranks of the $Q_i$ and minimize.
\end{proof}

\begin{remark}
The conditioning by $T^j-R_{ij}$ is essential to this proof.
The unconditioned ranks of several disjoint sets can each drop
under a single contraction. Once the surviving sets form a direct
sum, conditioning on all the other summands preserves every
surviving rank. That observation lets the proof count the cost of
each drop at most once.
\end{remark}

\begin{corollary}[Products over a class]\label{C:rowbudget}
Suppose $N\in\mathcal D$ and $M$ has rank $r$ with $m$ points in
its simplification. Assume either that $H$ is simple or that
$\mathcal D$ is closed under adjoining loops and parallel extensions.
If any member of $\Cprod(M,N)$ has a minor in
$\Cprod(M,H)$, then
\begin{equation}\label{C:rowineq}
 r\,\Cdefect_{\mathcal D}(H)\le(m-r)r(N).
\end{equation}
\end{corollary}
\begin{proof}
Group the parallel labels of $M$ into $m$ blocks of rows and
put all loop rows into one additional block of rank zero when
$\mathcal D$ is closed under adding loops. For a simple target
discard the loop rows. If $\mathcal D$ need not be closed under parallel
extension, first simplify the input product along these rows.
For a simple target $H$, a restriction of the target product to
$r$ basis rows is simple and no two retained positions can have
been parallel before contraction. A retained label also cannot
have a parallel mate among contracted labels. Thus the same
restriction is obtainable from the simplified input. In the simple case the $m$ rows have total excess
$(m-r)r(N)$ by the box ranks. The $r$ output rows form a direct
sum of copies of $H$ by Lemma~\ref{C:basic}. Apply
Theorem~\ref{C:budget}. With closure under adjoining loops and
parallel extensions one can instead keep the grouped blocks and
apply it directly for any $H$.
\end{proof}

\subsection{The obstruction from planar density}

Use as $\mathcal D$ the cycle matroids of planar multigraphs with
loops allowed. This class is closed under the operations just used.
If $H$ is simple, every $D$ having $H$ as a quotient is simple.
A simple planar graphic matroid of rank $a\ge2$ has at most
$3a-3$ elements. Indeed, identify one vertex from every nontrivial
component to make a connected simple planar graph on $a+1$
vertices. Euler's inequality applies. Hence for $s\ge2$,
\begin{align}
 \Cdefect_{\mathcal D}(\Ccomplete_s)
 &\ge\left\lceil\frac{\binom{s+1}{2}+3}{3}\right\rceil-s
 =\left\lceil\frac{(s-2)(s-3)}6\right\rceil
 =:b_s .\label{C:density}
\end{align}
Set $b_0=b_1=0$. In particular $b_4=1$, already enough to rule
out a uniform bound at the first nonplanar target.

\begin{proposition}\label{C:planar}
For any planar graph $G$ and simple rank-$r$ matroid $M$ on $m$
elements, a minor in $\Cprod(M,\Ccomplete_s)$ of a product with
$\Ccyc(G)$ requires
\[
             (m-r)\,r(\Ccyc(G))\ \ge\ r b_s .
\]
If $s\ge4$ and $M=U_{r,r+1}$, every such minor requires
$r(\Ccyc(G))\ge r b_s$, although products with every graphic
factor exist.
\end{proposition}
\begin{proof}
Apply \eqref{C:rowineq} and \eqref{C:density}. The indicated
circuit matroid has the binary representation consisting of the
identity matrix and one column of ones.
\end{proof}

For a $k$ by $k$ grid the rank is $k^2-1$. This proves the first
bound in Theorem~\ref{C:gridthm}. For $s\ge4$ we have
$b_s\ge s^2/48$, so the constant in the order estimate is uniform
also near $s=4$. On $m$ points one may take $r=m-1$. For comparison
the size of the target alone gives just
$2k(k-1)\ge\binom{s+1}{2}$ for nonempty $M$, independently of $r$.
For $s=2,3$ the upper bound can be taken independent of $r$. A square has a
triangle minor, and in a $3$ by $3$ grid the centre and a partition
of the boundary cycle into three connected arcs each containing a
neighbour of the centre give a $K_4$ minor.

\begin{corollary}[No universal finite replacement]\label{C:fixedgraph}
Let $G$ be a fixed graph and let $H$ be a simple connected matroid
which is not a minor of $\Ccyc(G)$. For every $r>r(\Ccyc(G))$ no
product of $U_{r,r+1}$ with $\Ccyc(G)$ has a minor in
$\Cprod(U_{r,r+1},H)$.
\end{corollary}
\begin{proof}
If $G$ has no nonloop edge the conclusion for a positive-rank
$H$ is immediate. Otherwise let $\mathcal D$ consist of finite
direct sums of minors of $\Ccyc(G)$. This is minor closed and
contains the free point. Connectedness excludes $H$ from this
class. Thus $\Cdefect_{\mathcal D}(H)\ge1$ in
Corollary~\ref{C:rowbudget}.
\end{proof}

In particular forcing a fixed simple connected graphic target by
a fixed graph for \emph{all} simple coloopless inputs is equivalent
to containment of the target as a cycle-matroid minor. The
sufficiency direction is Lemma~\ref{C:basic}. This resolves the
uniform version without planarity hypotheses on the input graph.
The equivalence concerns minors in actual products. The existence
of some other product with the target has a different quantifier.

\subsection{Contractions that reveal hidden sparsity}

The gap $m-r$ can be large even when a single contraction leaves
a free simplification. The following refinement detects this
phenomenon. Here $\operatorname{si}$ denotes simplification.

\begin{theorem}[Residual density]\label{C:residual}
Assume the hypotheses of Proposition~\ref{C:planar} with a target
minor as there. Put $p=r(\Ccyc(G))$. For every $F\subseteq E(M)$
of rank $f$, set $d=|E(\operatorname{si}(M/F))|-(r-f)$. There
exist $r$ integers $0\le s_i\le s$ with
\begin{equation}\label{C:residualineq}
 \sum_i(s-s_i)\le fp,\qquad \sum_i b_{s_i}\le dp.
\end{equation}
In particular if $M/F$ simplifies to a free matroid then
$fp\ge r(s-3)$ for $s\ge4$.
\end{theorem}
\begin{proof}
Choose the $r$ independent target rows and pull back their $r$
root stars of $s$ edges each. Together these $rs$ labels are
independent in the original minor. Impose the additional contraction
$F\times E(G)$ in the source. This costs at most $fp$ by
\eqref{C:box}, even if some target labels are themselves contracted.
Equivalently regard contracted labels as loops during this count.
Choose a maximal remaining independent subset of the stars and
let $s_i$ be its sizes in the separate rows. This gives the
first inequality.

In each row retain the clique on the root and the selected leaves.
Every edge between two selected leaves survives because each of
the original triangle's three spanning relations persists and
the two star edges remain independent. A contracted third edge
would make them dependent. All the retained cliques still have
their original joint rank, witnessed by the selected stars.
The restrictions therefore remain a direct sum of the
$\Ccomplete_{s_i}$. The additional contraction may be carried
out first, producing a product with $M/F$ by
Lemma~\ref{C:basic}. Apply Theorem~\ref{C:budget} to its grouped
parallel rows and use \eqref{C:density}. This proves the second
inequality. When $d=0$ each $s_i$ is at most three.
\end{proof}

\begin{example}[Many triangles on one spine]\label{C:book}
Let $M$ be the cycle matroid of $t$ triangles with one common edge
and otherwise disjoint vertices off the shared edge. Then $r=t+1$
and $m=2t+1$. The basic planar bound only requires
$p\ge (t+1)b_s/t$. Contract the common edge. Each page becomes
a parallel pair and the simplification is free. Hence every
planar source now needs $p\ge(t+1)(s-3)$. In particular at fixed
$s=4$ the grid side must grow at least as $\sqrt{t+2}$ even
though the nullity is comparable with the rank.
\end{example}

\section{Routing a basis through a planar crossing}
\label{C:upper}

\subsection{The role of a basis}

For the rest of this section $M$ is simple and coloopless of rank
$r\ge2$. A crossing will have a north to south track and a west
to east track. Transmitting every label separately on both tracks
would use order $m^2$ local intersections. Instead we arrange
contractions for a basis in one direction and use a path with a
private middle vertex to transfer the remaining labels. The same
argument works in both directions, even though the two choices of
basis can be different.

We give the construction with groups of labels. Define $\Cdepth(M)$
as the least $t$ for which a basis $I$ can be partitioned into
nonempty sets $X_1,\ldots,X_t$ such that for each $j$ there is a
basis $B_j=L_j\mathbin{\dot\cup}R_j$ with
\begin{equation}\label{C:layer}
 X_j\cap B_j=\varnothing,\qquad
 X_j\cup L_j\text{ and }X_j\cup R_j\text{ independent}.
\end{equation}
The minimization and the notation refer only to this construction.
There is no assumption of representability. A singleton group
$X_j=\{x\}$ always works. Take a basis omitting $x$ and choose
$y$ in the fundamental circuit of $x$ different from $x$.
Use $R_j=\{y\}$ and $L_j=B_j-\{y\}$. Exchange gives one required
independence and simplicity gives the other. In particular
$\Cdepth(M)\le r$.

\begin{theorem}[Grid bound from a grouped basis]\label{C:route}
Take $t=\Cdepth(M)$. Let $p$ be the least positive odd integer at
least $\sqrt{t/2}$, let $q=\lceil t/p\rceil$, and set
\[
 D=\max(8p-3,\,4q+17).
\]
For $s\ge2$ and $k\ge Ds+2$, every member of
$\Cprod(M,\Cgrid_k)$ has a minor in $\Cprod(M,\Ccomplete_s)$.
In particular $D\le4\sqrt{2t}+21$.
\end{theorem}

The proof keeps the track arrangement of \cite[Section~4]{Sprev} and
changes the crossing and the contractions. We spell out the
rank argument because identifying vertices of a graph after
contracting just some of their labels would be invalid.

\subsection{Two arms through a private vertex}

For a graph $H$ take $P\in\Cprod(M,\Ccyc(H))$. In this subsection
all edges incident with a named vertex are nonloops.
Let $U_v$ consist of every position on an edge avoiding $v$.

\begin{lemma}[Local independence]\label{C:local}
For an independent label set $J$ choose any edge $e_x$ incident
with $v$ for each $x\in J$. The positions $x_{e_x}$ contribute
$|J|$ to the rank over $U_v$. In particular an entire column
on one edge incident with $v$ is skew to $U_v$.
\end{lemma}
\begin{proof}
Contract the edges avoiding $v$ in the graph factor, using
Lemma~\ref{C:basic}. Each chosen edge is still a nonloop.
The rows indexed by $J$ form a direct sum in the quotient.
\end{proof}

\begin{lemma}[Transfer through a basis]\label{C:transfer}
Let $av,vb$ be a two-edge path with $a\ne b$. Let $F\subseteq U_v$.
Suppose that for each $x$ in some basis of $M$ there is an
$a$ to $b$ path avoiding $v$ such that all its positions in row
$x$ belong to $F$. Then for \emph{every} label $z$ the two positions
$z_{av},z_{vb}$ are parallel nonloops in $P/F$. Either one is
independent over all positions avoiding $v$.
\end{lemma}
\begin{proof}
The basis paths give the corresponding parallelisms by the graphic
row circuits. Hence the two entire columns have the same closure
in $P/F$. Each has rank $r$ there by Lemma~\ref{C:local}.
Choose any of the paths and write $T$ for its positions in row
$z$, whether contracted or not. In $P/F$ the row gives
\[
 z_{vb}\in\cl(\{z_{av}\}\cup(T-F)).
\]
By the equality of the column closures $z_{vb}\in\cl E_{av}$.
This column is skew to $T-F$ even after $F$ is contracted, since
it is skew to all of $U_v$. The two displayed containment conditions
put $z_{vb}$ in $\cl\{z_{av}\}$. Explicitly the intersection of
$\cl E_{av}$ and $\cl(\{z_{av}\}\cup(T-F))$ has rank at most one
by submodularity and contains $z_{av}$. Both positions are nonloops
by local independence.
\end{proof}

A pair of consecutive edges $av,vb$ as above will be marked in
a walk. The auxiliary set justifying the mark is local to that
pair. In the next lemma a walk in row $z$ means that every step
carries that label.

\begin{lemma}[Elimination along a walk]\label{C:walk}
In a closed walk in one row distinguish an unmarked edge occurring
exactly once. Mark disjoint pairs of consecutive steps with
auxiliary sets as in Lemma~\ref{C:transfer}. Require for each
pair that its internal vertex occur just once on the cyclic walk
and that every other auxiliary set avoid that vertex. Then the
distinguished position is spanned by the other unmarked positions
and all the auxiliary sets.
\end{lemma}
\begin{proof}
For no marks this is graphic closure, since the other steps give
a return walk. Unmark a pair $l,h$ provisionally. With $w$ the
distinguished position and $T$ the other unmarked positions
together with all auxiliary sets, induction gives
$w\in\cl(T\cup\{l,h\})$. Since $h\in\cl(T\cup\{l\})$, one may
discard $h$. The positions of $T$ and $w$ all avoid the internal
vertex, so $l\notin\cl(T\cup\{w\})$ by local independence.
Exchange gives $w\in\cl T$.
\end{proof}

The containment is proved in the uncontracted matroid. In
particular a later contraction may touch an internal vertex of
a mark. We never assume independence at that vertex after such
a contraction.

\subsection{The crossing and its rank}

Take four terminals $N,E',S,W$, using $E'$ to avoid confusion
with the label set. Define $c_0=N$, $c_t=u$ with intermediate
vertices $c_1,\ldots,c_{t-1}$. For each $j$ place three new
vertices $b_j,d_j,a_j$ between $c_{j-1}$ and $c_j$. Include the
following paths, with the indicated sets of labels contracted on
each edge.
\begin{align*}
 c_{j-1} b_j c_j &\quad L_j, &
 c_{j-1} a_j c_j &\quad R_j,\\
 W b_j d_j a_j E' &\quad X_j, &
 c_{j-1} d_j c_j &\quad \varnothing .
\end{align*}
Also include $WuE'$ with no contractions, and $uS$ with the
entire basis $I$ contracted. Keep the additional edge $NE'$ for
the desired output. This edge can be drawn around the upper right
of the crossing.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=.92,line cap=round,line join=round,
 every node/.style={font=\small}]
\coordinate (w) at (-3.7,0);\coordinate (e) at (3.7,0);
\coordinate (n) at (0,2.9);\coordinate (s) at (0,-3.65);
\coordinate (m) at (0,0);\coordinate (u) at (0,-2.9);
\foreach \y/\j/\top/\bot in {1.45/1/n/m,-1.45/2/m/u}{
 \coordinate (b\j) at (-1.6,\y);
 \coordinate (a\j) at (1.6,\y);
 \coordinate (d\j) at (0,\y);
 \draw[very thick,teal!75!black] (\top)--
 (b\j)--(\bot) (\top)--(a\j)--(\bot);
 \draw[dashed,black!65] (\top)--(d\j)--(\bot);
 \draw[very thick,orange!85!black] (w)--
 (b\j)--(d\j)--(a\j)--(e);
 \foreach \x in {a,b,d}{
 \fill (\x\j) circle(1.85pt);
 }
 \node[below left] at (d\j) {$d_{\j}$};
 \node at (-1.69,\y+.39) {$b_{\j}$};
 \node at (1.69,\y+.39) {$a_{\j}$};
 \node[teal!75!black] at (-.63,\y+.38) {$L_{\j}$};
 \node[teal!75!black] at (.63,\y+.38) {$R_{\j}$};
}
\node[orange!85!black] at (-2.86,1.06) {$X_1$};
\node[orange!85!black] at (-2.54,-.26) {$X_2$};
\draw[black!65,dashed] (w) to[bend right=26] (u)
 to[bend right=26] (e);
\draw[teal!75!black,very thick] (u)--node[right] {$I$}(s);
\draw[mrink,thick] (n) to[bend left=31] node[above right] {retained} (e);
\foreach \x in {n,w,e,s,m,u}\fill (\x) circle(2pt);
\node[above] at (n) {$N$};\node[right] at (e) {$E'$};
\node[left] at (w) {$W$};\node[below] at (s) {$S$};
\node[right] at (m) {$c_1$};\node[below left=1pt] at (u) {$u$};
\end{tikzpicture}
\caption{A two-layer crossing. Labels on a path apply to each of
its edges. Dashed paths are used for the marks. The middle vertex
$u$ stays distinct from the outgoing terminal $S$.}
\label{C:fig:cross}
\end{figure}

A vertical walk uses $c_{j-1}d_jc_j$ as a marked pair. The auxiliary
set consists of the two $L_j$ arms and two $R_j$ arms with their
contracted labels. Together these supply paths for the basis $B_j$
and avoid $d_j$. It then uses $uS$, where every label lies in the
closure of the contracted ones. A horizontal walk uses the single
marked pair $WuE'$. Its auxiliary set consists of the positions
on all four-edge horizontal paths with their contracted labels.
These supply paths for the basis $I$ and avoid $u$. Thus
Lemma~\ref{C:transfer} works in both directions. The two walks
will never be needed in the same crossing of a single walk
certificate.

For the rank calculation orient the four-edge paths left to right,
the two-arm paths from top to bottom and $uS$ towards $S$.
Process $N,W$ as already present. In layer $j$ process
$b_j,d_j,a_j,c_j$ in that order. Finish with $S$ and $E'$.
The incoming contracted labels at each new vertex are given in
the following table.
\begin{center}
\begin{tabular}{@{}llllll@{}}
\toprule
$b_j$ & $d_j$ & $a_j$ & $c_j$ & $S$ & $E'$\\
\midrule
$L_j\cup X_j$ & $X_j$ & $R_j\cup X_j$ & $B_j$ & $I$ & $I$\\
\bottomrule
\end{tabular}
\end{center}
All are independent, with no label counted twice at a vertex.
At $E'$ the labels arrive on several edges, which is why
Lemma~\ref{C:local} was stated in that form. Each group contributes
its full size over all positions previously processed, provided
those positions avoid the vertex. This proves independence of
the contracted set even over arbitrary positions on the incoming
side that avoid the new vertices.

The count is instructive. There are $2rt$ positions from the
vertical arms, $4r$ from the horizontal paths and $r$ from $uS$.
All $2rt+5r$ positions are independent under the preceding
condition. Thus the argument needs no rank estimate for
redundant contracted labels. The full, usually much larger, label
set appears only in the retained columns and the proof of
\emph{transfer}.

\subsection{A planar assembly of the crossings}

Use $s$ tracks, indexed by $1,\ldots,s$, with initial vertices $v_i$
and a root $o$ joined to all $v_i$. Track $i$ starts toward the
right in row $i$, turns down in column $i$ and terminates after
its last meeting. For $i<j$ place one crossing at column $i$,
row $j$. Its vertical track is $i$ and its horizontal track is $j$.
Contract connecting paths in the graph so that the output terminal
of one crossing is the input terminal of the next on its track.
The first input on track $i$ is $v_i$. The first index encountered
on a track is the least index other than its own, and the meetings
continue in increasing order.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1.03, line cap=round, line join=round]
\foreach \i in {1,...,5}{
 \draw[thick,teal!75!black] (.25,-\i)--(\i,-\i)--(\i,-5.48);
 \fill (.25,-\i) circle(1.7pt) node[left] {\scriptsize $v_{\i}$};
 \node[above,font=\scriptsize] at (\i,-.65) {\i};
}
\foreach \j in {2,...,5}{
 \pgfmathtruncatemacro{\last}{\j-1}
 \foreach \i in {1,...,\last}{
 \filldraw[draw=black!50,fill=white] (\i-.27,-\j-.27) rectangle
   (\i+.27,-\j+.27);
 \draw[very thick,mrink] (\i,-\j+.27)--(\i+.27,-\j);
 }}
\begin{scope}[shift={(6,-3)}]
 \draw[thin,black!55] (-.1,-1) rectangle (1.9,1);
 \draw[very thick,mrink] (.9,1)--(1.9,0);
 \draw[teal!75!black,dashed,->] (.9,.94)--(.9,-.94);
 \draw[teal!75!black,dashed,->] (-.04,0)--(1.84,0);
 \node[above] at (.9,1) {$i$ enters};
 \node[right] at (1.9,0) {$j$ leaves};
 \node[below] at (.9,-1) {$i$ leaves};
\end{scope}
\end{tikzpicture}
\caption{Track order for five vertices besides the root. Each short
diagonal is a retained edge. The path after the last meeting can
be omitted.}
\label{C:fig:tracks}
\end{figure}

Keep the $s$ whole columns on the root spokes and the whole column
on the edge $NE'$ in each crossing, naming the latter edge $ij$.
Let $U$ be the spoke columns and $F$ all positions prescribed for
contraction. The crossings can be processed in order of increasing
row and then increasing column. Every input is then an initial
vertex or an earlier output. Every internal vertex and each output
is new when processed. Thus the local independence calculation gives
\begin{equation}\label{C:survive}
 r_P(U\cup F)=sr+|F|.
\end{equation}
The spoke columns are consequently unchanged by contracting $F$.

Fix a row $z$ and a triangle of the desired complete graph, now
including the root as index zero. Connect the three retained edges
at each nonroot index by the portion of the corresponding track
between their attachments. At the root they already meet. This
yields a closed walk in the graph before contracting $F$.

\begin{lemma}[One direction per crossing]\label{C:directions}
In the walk just described no crossing is traversed in both
directions.
\end{lemma}
\begin{proof}
A crossing traversed on both tracks would have both indices
$i<j$ in the triangle. Let $h$ be the third vertex. The attachment
of $ij$ is at $N$ on track $i$, just before the crossing. Thus
a traversal on track $i$ requires $h>j$. Its other attachment
is at $E'$ on track $j$, just after the crossing. A traversal on
track $j$ requires $h<i$. These requirements are incompatible.
The same reasoning includes $h=0$ since the root spoke is first.
\end{proof}

Within one vertical passage each middle vertex $d_j$ is used just
once and is avoided by the auxiliary sets of all other layers.
Within one horizontal passage the same is true of $u$, which is
internal even at the last layer because of the extra edge $uS$.
No internal vertex can occur in another crossing. Hence the
hypotheses of Lemma~\ref{C:walk} hold, with any of the three
retained positions distinguished. An unmarked position on $uS$
is spanned by the contracted basis there. All triangle closures
therefore hold after contraction.

They imply all cycle closures by splitting a cycle along a chord
and inducting on its length. Consequently any spanning tree spans
its row, which has rank at least $s$ by \eqref{C:survive}. Every
forest is independent, and each row is the required graphic
matroid. For a set of labels $Z$ the column on $ij$ has rank at
most $r_M(Z)$ on these labels. Together with the $Z$ positions
at spoke $i$ it spans the $Z$ positions at spoke $j$. The two
spoke parts are skew and each has rank $r_M(Z)$, forcing equality.
The whole rank is $sr$ by the spoke spans. Lemma~\ref{C:basic}
proves the product claim for the assembled graph.

\subsection{Folding the planar graph into a square grid}

We describe the graph minor explicitly. In the following integer
coordinates $y$ increases downwards. A straight segment denotes all
unit edges along it. A branch set is connected by contracted edges.
All edges outside the listed paths and branch sets are deleted.

\paragraph{Parallel strips.}
Use $p$ strips numbered $i=0,\ldots,p-1$, centred at $x_i=8i$.
In each strip run three tracks on abscissas $x_i-2,x_i,x_i+2$
between heights $0$ and $4q$. Go down in even strips and up in
odd strips. The two side tracks are the branch sets for $W$ and
$E'$. In an even strip $W$ is on the left, in an odd strip on
the right. The middle track carries the vertical chain. Use $q$
cells in each strip centred at $(x_i,4h+2)$, $0\le h<q$, in
traversal order. Use the first $t$ cells for the layers and run
the three tracks straight through unused cells.

\paragraph{A cell.}
In local coordinates relative to a centre, first suppose the
direction is downwards. Use
\[
 b_j=(-1,0),\quad d_j=(0,0),\quad a_j=(1,0),\qquad
 c^-=(0,-1),\quad c^+=(0,1).
\]
Keep the four horizontal unit edges from $(-2,0)$ to $(2,0)$
and both vertical unit edges through $d_j$. Join $c^-$ and $c^+$
to $b_j,a_j$ through the four respective corners $(\pm1,\pm1)$.
Contract the corner to the adjacent $b_j$ or $a_j$. Rotate the
cell by a half-turn for upwards traversal. The middle tracks
between consecutive occupied cells, including through a bend, are
contracted to identify $c^+$ of one with $c^-$ of the next. The
side tracks are contracted throughout. Corners belonging to
distinct cells never meet.

\paragraph{Turns.}
At the bottom for even $i$ and the top for odd $i$, join strip
$i$ to $i+1$ if the latter exists. Join the side tracks nearest
each other by a rectangular detour of depth two, the middle tracks
at depth four, and the far side tracks at depth six. Explicitly
their successive horizontal intervals are
\[
 [x_i+2,x_{i+1}-2],\qquad [x_i,x_{i+1}],\qquad
 [x_i-2,x_{i+1}+2].
\]
These nested paths are disjoint. Each side track continues into
a track carrying the same terminal. Different turns at the same
end are disjoint by the spacing of the strips.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=.39,line cap=round,line join=round]
\foreach \i in {0,1,2}{
 \pgfmathtruncatemacro{\x}{8*\i}
 \draw[thick,mrink] (\x,0)--(\x,-8);
 \draw[teal!80!black,very thick] (\x-2,0)--(\x-2,-8);
 \draw[teal!80!black,very thick] (\x+2,0)--(\x+2,-8);
 \foreach \y in {-2,-6}{
  \draw[orange!80!black,thick] (\x-2,\y)--(\x+2,\y);
  \draw[thin] (\x-1,\y-1) rectangle (\x+1,\y+1);
  \fill (\x,\y) circle(.12);
 }}
\foreach \i/\dep in {2/2,0/4,-2/6}{
 \draw[thick] (\i,-8)--(\i,-8-\dep)--(8-\i,-8-\dep)--(8-\i,-8)
  (8+\i,0)--(8+\i,\dep)--(16-\i,\dep)--(16-\i,0);
}
\draw[thick] (0,0)--(0,8)--(8,8) (16,-8)--(16,-16)--(8,-16);
\draw[thick,teal!80!black] (18,0)--(18,7) (14,-8)--(14,-15)
(18,-8)--(18,-15);
\draw[thick,mrink] (0,7)--(18,7);
\draw[dashed,thick] (14,-15)--(18,-15);
\node[above] at (8,8) {$N$};
\node[below] at (8,-16) {$S$};
\node[left] at (-2,-4) {$W$};
\node[right] at (18,-4) {$E'$};
\begin{scope}[shift={(25,-4)},scale=1.68]
\draw[very thick,teal!75!black] (-2,1.75)--(-2,-1.75) (2,1.75)--(2,-1.75);
\draw[thick,mrink] (0,1.75)--(0,-1.75);
\draw[thick,orange!85!black] (-2,0)--(2,0);
\draw[thick] (-1,-1) rectangle (1,1);
\foreach \x in {-1,0,1}\foreach \y in {-1,0,1}\fill (\x,\y) circle(.065);
\node[above right] at (0,1) {$c^-$};
\node[below right] at (0,-1) {$c^+$};
\node[below left] at (-1,0) {$b_j$};
\node[below right] at (1,0) {$a_j$};
\node[below right] at (0,0) {$d_j$};
\end{scope}
\end{tikzpicture}
\caption{Three strips and two cells per strip, followed by the
local square-grid cell at larger scale. The middle track and two
terminal branch sets turn at separate depths.}
\label{C:snake}
\end{figure}

\paragraph{Terminals.}
Since $p$ is odd the chain starts at the top and ends at the
bottom. Extend the first middle track to $(0,-7)$ and join
horizontally to $(x_{p-1}+2,-7)$ on an upward extension of the
rightmost side track. This path supplies $NE'$, retaining one
edge and contracting the rest towards its ends. The left endpoint
is connected to $c_0$. Extend the last three tracks down to
height $4q+7$ and connect them horizontally there, retaining
one edge in each half. The middle point is $u$ and the two
halves give $WuE'$. Connect the start and finish of the middle
track outwards one additional row each and along that row to
$x=x_{p-1}/2$. At the bottom retain one edge of this final path
as $uS$. At the top contract the path into $N$. Use $y=2q$
for the terminals on the outermost side tracks. All outward
extensions clear the turns, whose depths are at most six.
The same coordinates work for $p=1$, when there are no turns.

The rectangle uses $8p-3$ columns and $4q+17$ rows. Both are odd.
Pad symmetrically to a square of side $D$, extending terminal paths
straight to the four side midpoints. These extensions are disjoint.
Now $p<\sqrt{t/2}+2$ and $q\le\sqrt{2t}+1$, giving the claimed
bound for $D$.

\paragraph{Global placement.}
Use an $s$ by $s$ array of disjoint $D$ by $D$ squares, leaving
two extra grid columns on the left. Used squares below the
diagonal contain the minor models just described. In each
diagonal square that needs a turn connect the west midpoint to
the south midpoint by a right angle through the centre. Adjacent
midpoints meet by one grid edge. Contract connecting paths and
turns. In the leftmost column contract a vertical path to $o$,
use one vertex of the second column at the height of each block
row centre for $v_i$, and keep the edges $ov_i$. Contract the
short connections from $v_i$ into the first block of the row.
Delete all unused edges. This realizes the assembled graph as a
minor in side $Ds+2$.

\begin{proof}[Conclusion of the grid bounds]
Lemma~\ref{C:basic} first gives a product on the assembled graph
as a minor of the grid product. Only then do we make the partial
column contractions used in \eqref{C:survive}. The row argument
already proved gives Theorem~\ref{C:route}. Taking $t\le r$
and using Proposition~\ref{C:planar} proves
Theorem~\ref{C:gridthm}.
\end{proof}

\section{Which labels can share one crossing layer?}
\label{C:groups}

\subsection{An intrinsic condition on flats}

Theorem~\ref{C:route} uses a partition of a basis. The partition
may be much smaller than the rank. We give a test for whether an
individual group can occur, compute the parameter for several
families, and separate a feature of the construction from an
intrinsic lower bound on all possible routings.

Call $X\subseteq E(M)$ feasible if it can play the role of one
$X_j$ in \eqref{C:layer}, allowing also the empty group. Thus $X$
is independent and some basis disjoint from it has a partition
into two parts each independent together with $X$. For a flat
$F$ put $\lambda_M(F)=r_M(F)+r_M(E-F)-r(M)$ as in the preceding
section.

\begin{theorem}[Flat criterion]\label{C:flat}
For a finite matroid $M$ a set $X$ is feasible if and only if
\begin{equation}\label{C:flatcriterion}
          2|X\cap F|\le r_M(F)+\lambda_M(F)
                  \qquad\text{for every flat }F.
\end{equation}
In particular the inequalities already imply independence.
\end{theorem}

We use the finite matroid partition theorem of Edmonds and
Fulkerson~\cite[Theorem~1c]{EFpart}.
Here is a proof of the form needed.

\begin{lemma}[Partition criterion]\label{C:partition}
For finite matroids $N_i$ on the same set $E$ there is a partition
$E=\dot\bigcup_i I_i$ with $I_i$ independent in $N_i$ precisely
when $|A|\le\sum_i r_{N_i}(A)$ for every $A\subseteq E$.
\end{lemma}
\begin{proof}
Necessity follows by counting. Induct on $|E|$ for sufficiency.
If a nonempty proper $A$ gives equality, apply induction on the
restrictions to $A$. Each part is then a basis of its restriction
by equality. Apply induction on the contractions by $A$, whose
inequalities follow by subtracting equality on $A$ from the
inequalities on $A\cup B$, for $B\subseteq E-A$. The two partitions
combine as required.

Otherwise choose an element $x$ and a matroid in which it is a
nonloop, which exists by the singleton inequality. Contract $x$
in that matroid and delete it from all others. On every nonempty
subset of the remaining ground set the old inequality was strict,
whereas the sum of ranks decreased by at most one. Apply induction
and insert $x$ into the part assigned to the chosen matroid.
The empty ground set starts the induction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{C:flat}]
First suppose $X$ is independent. Let $K$ be $M/X$ with $X$
restored as loops, so $r_K(A)=r_M(A\cup X)-|X|$. The required
basis exists exactly when $E$ can be partitioned into independent
sets for $K,K,M^*$. Indeed a basis split as in \eqref{C:layer}
has complementary dual basis. Conversely the complement of a
dual independent set spans $M$, so trim the two $K$ parts together
to a basis. By Lemma~\ref{C:partition} and the dual rank formula
the condition is
\begin{equation}\label{C:flatall}
 r_M(E-A)+2r_M(A\cup X)-2|X|\ge r(M)
                      \qquad(A\subseteq E).
\end{equation}
Replacing $A$ by $\cl_M(A\cup X)$ can only decrease the left
side. Thus one need only test flats containing $X$.

If $X$ is feasible then every subset is feasible with the same
split basis. Apply \eqref{C:flatall} to $X\cap F$ and $A=F$
to obtain \eqref{C:flatcriterion}. Conversely
\eqref{C:flatcriterion} at $F=\cl_M X$ implies
$2|X|\le 2r_M(X)$, hence independence. The required tests at
flats containing $X$ are now precisely \eqref{C:flatcriterion}.
\end{proof}

For example, taking $F=E$ bounds a group by $\lfloor r/2\rfloor$.
Taking $F=\cl X$ shows that the complement of the closure of a
feasible group must span $M$. The latter condition alone need
not suffice, as a larger flat may have too small a connectivity.

\subsection{Three families}

\begin{proposition}[Uniform inputs]\label{C:uniform}
For $r\ge2$ and $d\ge1$,
\[
 \Cdepth(U_{r,r+d})=
 \left\lceil\frac{r}{\min(d,\lfloor r/2\rfloor)}\right\rceil.
\]
If $k(M,s)$ is the least side forcing a product with
$\Ccomplete_s$ as a minor in all products of $M$ with the grid,
then for $s\ge4$,
\[
 k(U_{r,r+d},s)=\Theta\!\left(s\sqrt{\max(1,r/d)}\right)
\]
with uniform absolute constants.
\end{proposition}
\begin{proof}
A group must be avoided by a basis, so it has size at most $d$.
The bound $\lfloor r/2\rfloor$ was just proved. Conversely, if
both bounds hold choose any disjoint basis and split it as evenly
as possible. Each part together with the group has size at most
$r$ and is independent. Partitioning any fixed basis into groups
of that maximum size gives the formula. Theorem~\ref{C:route}
gives the upper bound. Every uniform matroid is representable
over $\QQ$ by distinct moment-curve columns, so products exist.
Proposition~\ref{C:planar} gives $(k^2-1)d\ge r b_s$, and
the number of positions gives $2k(k-1)\ge\binom{s+1}2$.
Together they give the lower bound.
\end{proof}

\begin{proposition}[Projective inputs]\label{C:projgroups}
Suppose $M$ is a simple rank-$r$ matroid, $r\ge2$, in which the
complement of every proper flat spans $M$. Then
\[
 \Cdepth(M)=\left\lceil r/\lfloor r/2\rfloor\right\rceil .
\]
This applies to every finite projective geometry of rank at least
two, including projective planes.
\end{proposition}
\begin{proof}
Every proper flat has $\lambda_M(F)=r_M(F)$. Thus an independent
set satisfies all proper-flat inequalities, leaving only the
whole-set bound. For a projective geometry choose a point $p$
outside the proper flat. Each point $z$ of the flat lies on a
line with $p$ containing a third point $w$. This point must lie
outside the flat, so its complement spans $z$.
\end{proof}

\begin{proposition}[Book inputs]\label{C:bookgroups}
Let $B_t$ denote the cycle matroid of the book with $t\ge1$
pages and common edge $e$. Then
\[
 \Cdepth(B_1)=2,\qquad \Cdepth(B_2)=3,\qquad
 \Cdepth(B_t)=\lceil(t+1)/2\rceil\quad(t\ge3).
\]
For each fixed $s\ge4$, $k(B_t,s)=\Theta_s(\sqrt t)$.
\end{proposition}
\begin{proof}
Write $a_i,b_i$ for the two edges off the spine in page $i$.
A flat missing $e$ contains at most one edge per page, and its
complement spans. A flat containing $e$ consists of $e$ and
some number $j$ of complete pages. If $j<t$ its rank is $j+1$
and its complement has rank $t-j+1$. Hence the right side of
\eqref{C:flatcriterion} is $j+2$. The whole ground set has
right side $t+1$.

No two chosen edges of a feasible group may lie on the same
page, counting the spine on every page. For $t\ge2$ this follows
from the bound at a single complete page. A group with three
edges on three pages is impossible by the bound at their three
complete pages when $t>3$, and by the whole-set bound at $t=3$.
For $t\ge3$ any two nonspine edges on distinct pages satisfy
every inequality. The set
$\{a_1,b_1,a_2,\ldots,a_t\}$ is a basis. Pair $a_1,b_1$ with
$a_2,a_3$ respectively, then pair the remaining singletons as
far as possible. The cases $t=1,2$ follow from the whole-set
bound. The grid estimate follows from Theorem~\ref{C:route} and
Example~\ref{C:book}. The book is graphic so the lower bound
is nonvacuous.
\end{proof}

In $B_3$ the feasible singleton $\{e\}$ cannot be augmented by
either member of the feasible set $\{a_1,a_2\}$. Thus feasible
groups, though hereditary, do not generally form a matroid.
Also the complement of $\cl\{a_1,a_2,a_3\}$ spans in $B_t$ for
$t\ge5$, and the whole-set inequality holds. The flat consisting
of their three complete pages with the spine violates the required
inequality. Both checks expose restrictions that would be missed
by counting the total number of labels alone.

\subsection{Disjoint summands and a limit of the parameter}

For simple coloopless $M=\bigoplus_i M_i$ one has
\begin{equation}\label{C:tauadd}
                \Cdepth(M)=\max_i\Cdepth(M_i).
\end{equation}
Indeed a basis and any split witnessing \eqref{C:layer} restrict
to corresponding data in every summand. Conversely pad the shorter
partitions with empty groups and combine their bases and splits
group by group. The analogous upper bound
$k(M,s)\le\max_i k(M_i,s)$ follows by taking minors in the direct
summands of an arbitrary product. In this last assertion equality
would require ruling out minor models that mix the input summands.

In fact the parameter of the routing need not give the correct
order of $k(M,s)$ for arbitrary disconnected $M$. Here is a
mechanism that makes this distinction explicit.

\begin{proposition}[Spare summands]\label{C:spare}
Fix $s\ge4$. There are simple coloopless matroids $M_j$ for which
$\Cdepth(M_j)$ tends to infinity while $k(M_j,s)$ stays bounded.
\end{proposition}
\begin{proof}
For $j\ge2$ put $A_j=U_{j,j+1}$ and $H=\Ccomplete_s$.
Use the binary incidence product $P_j$ of $A_j$ and $H$.
It is simple, since distinct pairs of distinct nonzero binary
columns give distinct pure tensors. It has rank $js$ and occurs
as a restriction of $L_j=\operatorname{PG}(js-1,2)$. Set
$M_j=A_j\oplus L_j$. By \eqref{C:tauadd} the parameter is at
least $j$. Use a grid of fixed side, depending on $s$ alone,
containing a smaller square grid of side sufficient for
Theorem~\ref{C:route} with $t\le3$, and one additional disjoint
edge. By Proposition~\ref{C:projgroups} that smaller grid suffices
for $L_j$. Every product on the large grid restricts, on the
$L_j$ summand and these graph edges, to a direct sum of a product
on the smaller grid and an entire extra copy of $L_j$. In the
first summand take a minor in $\Cprod(L_j,H)$, and in the extra
copy restrict to $P_j$. Their direct sum is a product of $M_j$
with $H$, as required.
\end{proof}

\section{Separating several degrees by a flag of flats}
\label{R:flags}
An ordinary fourth power combines all pairings of four
letters into a single label. A square of a square keeps the
different pairings separate. There is another way to obtain
products, using the different positions that the letters of a
monomial occupy in a flag. It works for a prescribed ordinary
power. We develop it first without any representability assumption.

Write $\RU_d$ for the class of finite matroids with a full ordinary
symmetric power of degree $d$, and put
$\RU=\bigcap_{d\ge1}\RU_d$.
Our conventions are those of Section~\ref{F:pre}.
A chain through degree $d$ has fixed lower levels and every
multiplication rule holds between those levels. A chain is
\emph{infinite} if the rules hold on every finite initial segment.
The existence of arbitrarily long chains is equivalent to existence
of an infinite chain. Indeed, there are finitely many labelled
choices on each finite initial segment. Starting at the first term,
choose a successor admitting arbitrarily long continuations and
repeat.

\subsection{The leading terms of a flag}
Let $P$ be a loopless matroid on $E$ and fix a flag of flats
\[
    \Rfil\colon \varnothing=F_0\subsetneq F_1\subsetneq\cdots
            \subsetneq F_s=E.
\]
Put $E_i=F_i\setminus F_{i-1}$ and $P_i=(P|F_i)/F_{i-1}$.
For a monomial $z$, let $\nu_i(z)$ count its letters in $E_i$,
with multiplicities. Write $\nu(z)=(\nu_1(z),\ldots,\nu_s(z))$.
A profile $\Rdeg$ has nonnegative integer coordinates. Put
$|\Rdeg|=\sum_i\alpha_i$ and $A_i=\sum_{j\le i}\alpha_j$.
For $t=|\Rdeg|$ let
\begin{align*}
  L_{\Rdeg}&=\{z\in\Sym^t E:\nu(z)=\Rdeg\},\\
  \Rex_{\Rdeg}
     &=\{z\in\Sym^t E:
          \textstyle\sum_{j\le i}\nu_j(z)> A_i
          \ \text{for some }i\}.
\end{align*}
In the second line one excess suffices even if some other partial
sum is deficient. For an ordinary chain $Q_1,\ldots,Q_d$ define
\begin{equation}\label{R:grade}
 \Rmat_{\Rdeg}=(Q_t/\Rex_{\Rdeg})|L_{\Rdeg},
 \qquad
              Q_t^{\Rfil}=\bigoplus_{|\Rdeg|=t}\Rmat_{\Rdeg}.
\end{equation}
We use a rank-one unit with label $1$ in degree zero. A
multi-factor tensor product means that every Cartesian box
has rank the product of the component ranks.

\begin{theorem}[Flag splitting]\label{R:split}
For $1\le t\le d$ the matroids $Q_t^{\Rfil}$ form an ordinary
symmetric chain for the direct sum $P_1\oplus\cdots\oplus P_s$.
The following assertions hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For any bases $B_i$ of the layers, the set
$\prod_i\Sym^{\alpha_i}B_i$ is a basis of $\Rmat_{\Rdeg}$.
\item Multiplication by a fixed monomial $u$ identifies
$\Rmat_{\Rdeg}$ with its labelled image in
$\Rmat_{\Rdeg+\nu(u)}$ whenever the target degree is at most $d$.
\item $\Rmat_{\Rdeg}$ is a tensor product of the induced powers of
the layers in degrees $\alpha_i$. The assertion also holds after
grouping the indices into disjoint blocks and using the corresponding
mixed profiles as the factors.
\end{enumerate}
The matroid of each individual profile is a minor of the given
power $Q_t$. No common minor assertion for the direct sum in
\eqref{R:grade} is required.
\end{theorem}

\begin{proof}
Call $B=\bigcup_i B_i$ adapted. It is a basis of $P$, since its
intersection with each $F_i$ is a basis there. The monomials on
$B$ form a basis of $Q_t$. A letter from $F_i$ may be expanded in
the basis of $F_i$ by the closure rule for one slot. Thus
$\Rex_{\Rdeg}$ is spanned by its intersection with this monomial
basis. In fact no replacement by an earlier letter can decrease
any prefix count. In the quotient, each label of profile $\Rdeg$
is spanned by basis monomials of that same profile, since any
strict move to an earlier layer makes a prefix excessive.
These basis monomials survive independently. This proves (i),
including the rank formula
\[
            r(\Rmat_{\Rdeg})=
               \prod_i\binom{r(P_i)+\alpha_i-1}{\alpha_i}.
\]

For (ii) a rank count on an entire image must be accompanied by a
comparison of ranks on subsets. First take $u=x$ a single letter
from layer $i$. Write $\boldsymbol\beta=\Rdeg+\nu(x)$. Then
$x\Rex_{\Rdeg}\subseteq\Rex_{\boldsymbol\beta}$. In degree $t+1$
contracting $x\Rex_{\Rdeg}$ alone induces exactly $\Rmat_{\Rdeg}$
on $xL_{\Rdeg}$ by the original multiplication rule. Contracting
the remaining elements of $\Rex_{\boldsymbol\beta}$ can only
decrease subset ranks. Choose the layer basis $B_i$ to contain
$x$. By (i), the images of the basis in (i) are still independent
in $\Rmat_{\boldsymbol\beta}$. Thus the decrease of rank is zero
on the whole image. For a contraction by $D$ the loss on $X$ is
\[
                         r(D)-r(D\mid X),
 \qquad r(D\mid X)=r(D\cup X)-r(X).
\]
It is nondecreasing in $X$ by submodularity. Hence the decrease
is zero on every subset of the image. Iterate one letter at a time,
choosing the adapted basis afresh. The letters of $u$ need not be
independent.

In degree one the construction on layer $i$ contracts exactly
$F_{i-1}$ and restricts to $E_i$. Addition of a fixed profile is
injective on profiles. Consequently the maps in (ii) assemble to
the required multiplication rule on the direct sums. Their total
rank in degree $t$ is the number of monomials on $B$ of degree $t$,
by partition according to profile. This proves the chain assertion.

For (iii), consider any grouping of the indices. Fixing the
monomials from all but one group gives the required fibre by
(ii). Choose bases of the factors consisting of their adapted
monomials. Their Cartesian product has the correct size and is
independent by (i). Any other product of factor bases spans, by
replacing one component at a time in a fibre. It has the same
size and is independent. For a box, choose bases inside the
component subsets, extend each to a basis of its factor, and apply
the same spanning argument inside the box. This proves the claim.
\end{proof}

\begin{corollary}\label{R:flagminor}
Both $\RU_d$ and $\RU$ are closed under passage to the direct sum
of the successive layers of a flag, followed by arbitrary minors
in the separate summands. If one layer contributes a prescribed
minor $N$ and two others contribute triangles, one can in particular
obtain $N\oplus\Delta\oplus\Delta$.
\end{corollary}

\begin{proof}
Apply Theorem~\ref{R:split} and Lemma~\ref{lem:symminor}.
Loops can be removed before forming the flag. To restore a loop
declare every monomial containing it to be a loop.
\end{proof}

\begin{remark}
This includes closure under taking the matroid of a face of a
matroid base polytope. Assign a real weight to each element, in
descending blocks of equal weight. A basis has maximum weight
exactly when its intersection with every initial union of blocks
has the rank of that union. Indeed the weight is a constant plus
the sum of those intersection sizes multiplied by the strictly
positive successive weight gaps, and greedy choice attains all the
individual maxima. In each block first remove the labels spanned
by earlier blocks. Such labels are loops of the maximum-weight
matroid. The ranks of the initial unions are unchanged and those
unions in the restriction now form a flag of flats, possibly with
repetitions. Its layer bases combine to give precisely the
maximum-weight bases. Restore the loops at the end.
\end{remark}

\subsection{Direct sums and the first compatibility conditions}

In degree two the mixed terms already appear in
Proposition~\ref{R:pair}. Higher degrees require transition
maps between profiles in addition to the correct ranks within
each profile.

\begin{proposition}[Assembly in all degrees]\label{R:assembly}
Fix loopless matroids $M_1,\ldots,M_s$. To specify an ordinary
chain on their direct sum through degree $d$ is equivalent to
specifying the following data for profiles of weight at most $d$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item A chain on each summand and a product of the corresponding
pure powers for every mixed profile.
\item For each letter of each summand, its multiplication image
is a labelled copy of the preceding profile matroid whenever both
profiles occur.
\end{enumerate}
\end{proposition}

\begin{proof}
In a chain on a direct sum the ambient monomial basis partitions
into the bases of the profiles. Each profile is spanned by its own
part, since each letter is spanned in its summand. Thus the power
itself is the direct sum of its profile restrictions. In particular,
the extra contractions in \eqref{R:grade} do not change those
restrictions. Theorem~\ref{R:split} supplies (a) and (b). Conversely,
take the direct sum of the matroids in each degree. The adjacent
maps assemble because profiles stay distinct after addition of a
common vector. Their composites are the required multiplication
maps. The rank follows from the monomial count.
\end{proof}

\section{Two triangles, one mixed profile and a common division ring}
\label{R:tri}

We use two copies of a three-point line to construct a graph
product with a prescribed lower degree as its first factor.
The resulting representation theorem gives one division ring
for every level of a chosen chain. It makes no assertion of
linearity for the multiplication maps between those levels.

\subsection{Two triangles as independent factors}

Let $\Rgrid_{a,b}$ be the cycle matroid of the grid on
$\{0,\ldots,a\}\times\{0,\ldots,b\}$. Write
$\Rgrid^+_{a,b}$ for the cycle matroid after adjoining an apex
adjacent to all vertices. Denote a three-point line by $\Delta$.

We use the following elementary rank argument, also used for
net constructions in \cite{Latin}.
For a grid $G$, let $G^+$ be the graph with one additional
vertex $o$ and all spokes $ov$ for $v\in V(G)$.

\begin{lemma}[A rectangular array]\label{A:apex}
Let $p_v$ be independent points indexed by $V(G)$ and take
one distinct further label $q_{vw}$ for each edge $vw$ of $G$.
Suppose $p_v,p_w,q_{vw}$ form a triangle. If for each cell
the two pairs of opposite edge labels span a common nonloop,
the $p$ and $q$ labels induce the cycle matroid of $G^+$,
with $p$ the spokes.
\end{lemma}
\begin{proof}
Any spanning tree of $G^+$ spans the spokes by propagation
along paths from $o$. Thus all such trees are bases, since
the spokes form a basis, and all forests are independent.
The four edge labels of a cell have rank at most three by
submodularity and hence form a circuit. The horizontal edges
and the leftmost column of vertical edges form a tree on the
grid. Applying the cell circuits from left to right shows it
spans all grid edges. Their total rank is therefore $|V(G)|-1$.

A grid cycle is dependent. Indeed, attach edges to the cycle
adding one new vertex at a time until all vertices occur.
Every such edge increases rank because it spans the new spoke
together with an old one and all previous edges were spanned by
old spokes. Thus the rank of a cycle on $k$ vertices is at most
$|V(G)|-1-(|V(G)|-k)=k-1$. Finally a cycle through $o$
has more edges than incident grid vertices and is spanned by
the spokes at those vertices. This proves the assertion.
\end{proof}

\begin{theorem}[Finite extraction]\label{R:extract}
Let $N$ be loopless. In every ordinary chain of
$N\oplus\Delta\oplus\Delta$ through degree $h+a+b$,
with $h,a,b\ge1$, the top degree has a restriction in
\[
                  \TT(H_h,\Rgrid^+_{a,b}),
\]
where $H_h$ is the given pure degree-$h$ restriction on $N$.
Consequently one also obtains a product with $\Rgrid_{a,b}$.
The same conclusion holds with $H_h$ replaced by any restriction
of it. When the factors come from three layers of a flag, the
result is a minor in the original degree $h+a+b$.
\end{theorem}

\begin{proof}
Let the two lines have labels $u,v,w$ and $x,y,z$.
Use the mixed profile $(h,a,b)$. By
Proposition~\ref{R:assembly} and Theorem~\ref{R:split}, its
matroid is a product of $H_h$ with the restriction $T$ to
profile $(0,a,b)$ in degree $a+b$. In $T$ the following are
independent points:
\[
               p_{ij}=u^i v^{a-i} x^j y^{b-j}
               \qquad(0\le i\le a,\ 0\le j\le b).
\]
Replace a single $v$ by $w$ for the edge from $(i,j)$ to
$(i+1,j)$, and a single $y$ by $z$ for the edge from $(i,j)$ to
$(i,j+1)$. Each edge and its two endpoints are a triangle.
For a unit cell the monomial obtained by both replacements at
its lower left corner is a nonloop in the span of each opposite
pair of edges. The assertions follow directly from the one-letter
multiplication rule. Lemma~\ref{A:apex} now identifies this
restriction of $T$ with $\Rgrid^+_{a,b}$. Restrict the product to
the two indicated sides. In the flag case use the single minor
in \eqref{R:grade}. The assertions concern restrictions of the
three layers. If further contractions in the layers are needed,
first pass to the induced chain by Lemma~\ref{lem:symminor}.
These contractions act separately within the profiles of the
direct sum. The indicated mixed profile is consequently a minor of
its original single profile, even after the additional contractions.
\end{proof}

\begin{example}
Take $h=2$ and $a=b=1$. Degree four supplies the four independent
spokes $vx,ux,vy,uy$, two horizontal links $wx,wy$ and two
vertical links $vz,uz$. The point $wz$ completes both pairs of
opposite links to triangles. Thus for every pair of letters of
$N$ there is a wheel on four rim vertices, and the four spoke
blocks together have rank $4\binom{r(N)+1}{2}$. In a field model
the wheel can be seen by multiplying linear forms. In the
abstract argument the extra point $wz$ supplies the rim dependence.
\end{example}

\subsection{The simultaneous conclusion}

\begin{lemma}[A common ring for a countable list]\label{R:count}
Suppose that every finite initial sublist of a countable list
of finite matroids is representable over a common division ring
which may depend on that sublist. Then the list is representable
over a single at most countable division ring. If all the rings have the same characteristic, this characteristic may be preserved.
\end{lemma}

\begin{proof}
For the first $n$ matroids choose a ring $K_n$ and matrices of
the given ranks over $K_n$. On positive integers take a nonprincipal
ultrafilter. Two sequences of entries are equivalent if they
agree on a set in the ultrafilter. Pointwise operations make the
quotient a division ring, since a nonzero sequence class can be
inverted on the set where its entries are nonzero. For the $i$th
matroid use the given matrices for $n\ge i$ and zero matrices
of the same dimensions before then. Each basis submatrix has
an inverse in the quotient by taking its inverses eventually.
For every dependent set take a relation with one coefficient
normalised to one. Among finitely many choices of this position,
one occurs on a set in the ultrafilter. The corresponding
relation survives. These checks give the desired representations.
Restrict to the division subring generated by all matrix entries
and the entries of the finitely sized witnesses just used.
This ring is at most countable. A common positive characteristic
persists, and if all $K_n$ have characteristic zero then every
positive integer times the unit remains nonzero.
\end{proof}

\begin{lemma}[Packing the components]\label{R:pack}
Let $N$ be loopless, with connected components $N_1,\ldots,N_c$,
where $c>0$. In any ordinary chain on $N$ through degree $ch$,
the mixed profile $(h,\ldots,h)$ gives a connected restriction
$L_h$. Every level of the chain through $h$ is a direct sum of
matroids isomorphic to restrictions of $L_h$.
\end{lemma}

\begin{proof}
In a fixed profile, one may pass from any monomial to any other
by changing one letter at a time within its component. The two
monomials at each step belong to a connected copy of that
component by multiplication with all unchanged letters. This
proves connectivity, including the singleton case. A profile of
weight at most $h$ has each entry at most $h$. Multiply all its
labels by the same monomial making up the coordinate deficits.
The result is a labelled copy inside $L_h$. Apply
Proposition~\ref{R:assembly} to the original level.
\end{proof}

\begin{theorem}[Two auxiliary lines]\label{R:common}
Suppose $N\oplus\Delta\oplus\Delta$ admits an infinite ordinary
chain. In \emph{every} such chain, all the pure levels on $N$
are representable over one at most countable division ring.
The same holds for the levels induced on $N$ whenever it occurs
as a layer minor with two other layers having triangle minors in
a flag of a matroid in $\RU$.
\end{theorem}

\begin{proof}
Ignore loops. The all-loop case is immediate. For each $h$ use
$L_h$ from Lemma~\ref{R:pack} inside degree $ch$. In degree
$ch+2m$ apply Theorem~\ref{R:extract} to get a product of
$L_h$ with $\Rgrid_{m,m}$. This works for every $m$ with the
same $L_h$. The grid criterion of
\cite[Theorem~A(i) and Section~4]{Sprev} yields a division ring
representing the connected $L_h$.

For completeness, there is also a direct route to the required
division rings using only Proposition~\ref{C:geometry}. It is enough to take $h\ge3$. If
all components have rank one, $L_h$ has rank one. Otherwise
its rank is at least $h+1$, by the monomial count in a
component of rank at least two. Every $K_2^{[n]}$ is a minor
of a sufficiently large grid. Indeed start with a polygonal
plane drawing, obtained by adding each new triangle in a thin
strip along its edge, taking disjoint angular sectors near shared
endpoints. Use disjoint small boxes at the vertices and disjoint
open strips around the remaining edge arcs, meeting the
corresponding boxes at separate ports. A sufficiently fine square
mesh contains a connected patch in every box and a path in
each strip joining the two patches, as one sees by following
the mesh squares traversed by a polygonal arc. Contract the
patches and shorten paths. Thus Lemma~\ref{C:basic}
gives every $N_n$ as second factor. Apply
Proposition~\ref{C:geometry} with no additional minor constraint
to the simplification of $L_h$ and restore parallel points.

By Lemma~\ref{R:pack} this ring suffices
for every level through $h$, using block matrices for direct
sums. Apply Lemma~\ref{R:count}. For layers, use
Corollary~\ref{R:flagminor} with the induced multiplication
rules, passing to the prescribed minors in every degree.
\end{proof}

\begin{corollary}[Copies]\label{R:copies}
If $M^{\oplus k}\in\RU$ and $k\ge3$, then the entire chain
induced on any $k-2$ of its copies is representable level by
level over one division ring. In particular $M$ itself is
representable over a division ring.
\end{corollary}

\begin{proof}
If $M$ has a circuit of size at least three, contract all but
three of its elements within that circuit to obtain a triangle
minor. Use one such minor from each of the two omitted copies. The contractions in these copies have no effect on the retained pure profiles by Proposition~\ref{R:assembly}.
If there is no such circuit then the simplification is free.
A power of a free matroid is free by the monomial basis count.
Changing a letter to a parallel mate gives a parallel monomial,
and multiples of loops are loops. Thus all levels in the latter
case are representable even over the prime field of order two.
\end{proof}

\begin{corollary}\label{R:allcopies}
The following properties of a finite matroid $M$ are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $M^{\oplus k}\in\RU$ for all positive integers $k$.
\item There is one at most countable division ring over which
every $M^{\oplus k}$ has an infinite ordinary chain with every
level representable. The chains may be taken to agree on
restriction to earlier copies.
\end{enumerate}
\end{corollary}

\begin{proof}
Choose for each $n$ a chain on $n+2$ copies and restrict to
the first $n$. By Corollary~\ref{R:copies} all levels there are
representable over one ring. For each fixed $j$ there are
finitely many labelled possibilities for the first $j$ levels
on the first $j$ copies. Pass to a subsequence fixing this
finite portion, successively for all $j$, retaining only indices
$n\ge j$ at step $j$. The stabilized portions agree on overlaps
and every finite portion is simultaneously representable.
Lemma~\ref{R:count} gives the ring. The reverse implication
forgets the coordinates.
\end{proof}

\subsection{Putting the auxiliary lines through existing points}

There is a useful variant in which one point of each line already
belongs to $N$. It permits two distinct attachments. In particular
the two new lines need not meet.

\begin{proposition}[Two attached triangles]\label{R:wings}
Let $N$ be a positive-rank restriction of $P$. Suppose there are
four distinct new elements $p,p',q,q'$ and nonloops $u,v$ of $N$
such that
\[
    \{u,p,p'\},\quad \{v,q,q'\}\text{ are triangles},\qquad
    r_P(E(N)\cup\{p,q\})=r(N)+2.
\]
Allow $u=v$. The finite conclusion of Theorem~\ref{R:extract}
holds for $P$ with the prescribed pure restriction on $N$.
In particular every infinite ordinary chain of $P$ induces on
$N$ levels representable over a common division ring.
\end{proposition}

\begin{proof}
Delete loops. Use the monomials
\[
                 u^{a-i}p^i v^{b-j}q^j\,t,
       \qquad 0\le i\le a,\quad 0\le j\le b,\quad
                 t\in\Sym^h E(N)
\]
for the vertices at $t$. Edge multipliers replace one $u$ by
$p'$ or one $v$ by $q'$, respectively. Even when $u=v$ the
multiplicity of the shared letter is determined by the indices
and the prescribed degrees. The indices are read from the
exponents of $p,q$, and $p',q'$ mark the kind of edge.
After the multiplier has been determined, cancelling it recovers
$t$. Thus the grid labels at different positions are distinct
even when the label $t$ also uses $u$ or $v$.

Choose a basis of $N$ containing $u,v$ if independent, or $u$
if parallel. In the parallel case replace all occurrences of $v$
in the multipliers by $u$ up to parallelism. The basis so chosen
extends by $p,q$ to an independent set. All vertex monomials
multiplied by degree-$h$ basis monomials are independent together,
as distinct monomials on this enlarged basis. They span the
vertex blocks. For fixed $t$ the vertices are therefore independent
and the two replacements give the unit-cell incidences of
Lemma~\ref{A:apex}. Conversely every vertex or edge multiplier
gives a copy of the same $H_h$ by the original multiplication
rule. The total rank is $(a+1)(b+1)r(H_h)$, since the edge
labels are spanned by vertices. Lemma~\ref{C:basic} proves the claim.
If $N$ had loops, restore all its degree-$h$ labels involving a
loop as loops at every vertex and edge. Apply the packing argument of
Theorem~\ref{R:common} for the last assertion.
\end{proof}

\section{Using a square to identify two copies}\label{F:identify}

\subsection{Normalization over a division ring}
We give the specific normalization calculation from
\cite[Section~8]{Sprev} used in the proof. The choice of the
same spanning tree in the two factors is important.

\begin{lemma}\label{lem:lift}
Let $M$ be connected and loopless, with basis $I$. Form the
graph with edges $ia$ for $i\in I$, $a\notin I$ such that
$a\notin\cl_M(I-\{i\})$. Fix a spanning tree. In any representation
of any member of $\TT(M,M)$ over a division ring $K$, the columns
$v_{ab}$ may be rescaled on the right so that
\[
        v_{ab}=\sum_{i\in I}v_{ib}U_{ia}
               =\sum_{j\in I}v_{aj}V_{jb}.
\]
The matrices $U,V$ represent $M$, have all tree coefficients
equal to one, and each entry of $U$ commutes with each entry of $V$.
\end{lemma}
\begin{proof}
At first allow coefficients $U^b_{ia}$ and $V^a_{jb}$ depending
on the fixed letter of the fibre. Their supports are independent
of that letter by the row and column matroids. The graph is
connected since otherwise the partition into components separates
the basis coordinates and would split $M$. Comparing coefficients
of $v_{ij}$ in the two expansions gives
\[
                V^i_{jb} U^b_{ia}=U^j_{ia}V^a_{jb}.
\]
First normalize the $U$ coefficients on the chosen tree in a
single fibre $b_0$. Multiplying $v_{ab_0}$ by $s_a$ changes
$U^{b_0}_{ia}$ to $s_i^{-1}U^{b_0}_{ia}s_a$, so each tree
edge determines a new multiplier successively. Traverse the
tree in the second factor from $b_0$. At an edge $jb$, if
the $b$-fibre has already been fixed, multiply all $v_{aj}$
by the corresponding current $V^a_{jb}$. If the $j$-fibre
was fixed, multiply the $v_{ab}$ by their corresponding
inverses. This gives $V^a_{jb}=1$ for all $a$ on that edge.
The displayed relation now identifies the two corresponding
$U$ matrices. It follows that every fibre has the same $U$.
For arbitrary $j,b$ the relation becomes
$V^i_{jb}U_{ia}=U_{ia}V^a_{jb}$. Taking $ia$ along the first
tree shows that $V^i_{jb}=V^a_{jb}$ throughout, giving a single
$V$ and the asserted commutations. Either matrix represents $M$
by any corresponding fibre.
\end{proof}

\subsection{The identification condition}

Here is a reduction which keeps just a basis of the third copy
used in the contraction argument of \cite[Section~10]{Sprev}. Its hypotheses can all be
read off a rank table. For a loopless matroid $M$ of positive rank $r$
with $n$ elements, take two labelled copies $X,Y$, writing their
points as $x_a,y_a$. Use a disjoint set $Z$ of $r$ new labels.
Call a matroid $A$ on $X\cup Y\cup Z$ admissible in this section
when
\begin{enumerate}[label=\textup{(\alph*)}]
\item $A|(X\cup Y)=M\oplus M$ on the given labels and $r(A)=2r$,
\item $Z$ is independent and in $A/Z$ the $X$ copy still gives
$M$, with $y_a$ parallel to $x_a$ for every $a$.
\end{enumerate}
We do not require a third copy of $M$, nor a product structure on
$A$. In a field model choose a matrix $(v_a)$ for $M$ and take
\[
                    x_a=(v_a,0),\quad y_a=(0,v_a),\quad
                    Z=\{(v_i,-v_i):i\in I\},
\]
where $I$ is any basis. The sum of the two vector coordinates
realises the quotient in (b).

\begin{lemma}[Identification by contraction]\label{R:identify}
If an admissible $A$ has a symmetric square represented over a
division ring $K$, then $M$ is representable over a field of
the same characteristic.
\end{lemma}

\begin{proof}
Take a connected component of $M$ with ground set $S$ and
basis $I$. The labels $x_a y_b$ for $a,b\in S$ form a tensor
product of this component with itself. The fibres are the two
given copies, and the labels on $I\times I$ are independent by
(a) and the monomial basis property. Use Lemma~\ref{lem:lift}
with the same tree in the two factors. It gives rescaled columns
$v_{ab}$ with coefficient matrices $U,V$ whose entries commute
across the matrices, with tree entries one in each.

In the represented square quotient by the span of all monomials
having at least one factor in $Z$. By Lemma~\ref{lem:symminor}
we obtain a square of $A/Z$. By (b) the images of $v_{aj}$
and $v_{ja}$ are nonzero and parallel, for any fixed $j\in I$.
Write $\bar v_{ja}=\bar v_{aj}s_a$, with $s_j=1$. The
family $(\bar v_{ij}:i\in I)$ is independent because these
labels in the quotient are in the row at $y_j$ over the
independent $X_I$. Thus in
\[
  \sum_i\bar v_{ij}U_{ia}s_a
        =\bar v_{aj}s_a=\bar v_{ja}
        =\sum_i\bar v_{ji}V_{ia}
        =\sum_i\bar v_{ij}s_iV_{ia}
\]
comparison of coefficients gives $U_{ia}s_a=s_i V_{ia}$. Along the tree all $s_a$ agree,
so $U=V$. Thus the entries within $U$ commute and generate
a commutative subfield representing that component by row reduction. A one-point component imposes no
condition. These component fields have the same characteristic.
Their tensor product over the prime field is a nonzero commutative
algebra, and dividing by a maximal ideal embeds them all into
one field. Use direct sums there.
\end{proof}

\begin{corollary}\label{lem:collapse}
If $A\in\TT(M,\Delta)$ has a symmetric square representable over
a division ring $K$, then $M$ is representable over a field of
the same characteristic.
\end{corollary}
\begin{proof}
Delete loops of $M$ and denote the three copies by $X,Y,T$.
Take a basis $Z$ of $T$. On $X\cup Y\cup Z$, condition (a)
follows from the two independent columns of the product.
To check (b), contracting $Z$ has the effect of contracting
the whole $T$ column. Lemma~\ref{C:basic} gives the
product with $\Delta$ contracted by one point. Thus $x_a,y_a$
are parallel and the $X$ copy retains its ranks. Use the
restricted square in Lemma~\ref{R:identify} and restore loops.
This is the contraction principle of \cite[Section~10]{Sprev}.
\end{proof}

\subsection{The number of labels}
\begin{theorem}[A test on $2n+r+4$ labels]\label{R:small}
For a loopless $M$ of positive rank the following are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $M$ is representable over a field.
\item There exists an admissible $A$ with
$A\oplus\Delta\oplus\Delta\in\RU$.
\item Some admissible $A$ has a four-element extension of the form
in Proposition~\ref{R:wings}, with $N=A$, belonging to $\RU$.
One may require both attachment points to be a specified $x_a$.
\end{enumerate}
The last test uses rank $2r+2$. In each test existence of a
possibly different choice through each finite degree suffices.
\end{theorem}

\begin{proof}
Use the displayed field model. For (ii) add two lines in disjoint
new summands. For (iii) take two independent new coordinates
$p,q$ modulo the old span, and use $p'=p+x_a$, $q'=q+x_a$.
Products of linear forms give the powers. Conversely (ii) and
(iii) each supply a division-ring representation of a square
of $A$ by Theorem~\ref{R:common} and
Proposition~\ref{R:wings}, respectively. Lemma~\ref{R:identify}
finishes. On a fixed finite labelled ground set there are only
finitely many rank functions. If the matroid can vary with the
degree, one choice therefore has arbitrarily long chains.
\end{proof}

The diamond criterion
of \cite[Theorem~D]{Sprev} uses a fixed tensor factor on five
elements. Theorem~\ref{R:small} allows a rank-table extension
problem, with fewer labels for large inputs. The smallest
possible fixed tensor factor is a separate question.

\begin{corollary}[Sharing a base point]\label{R:shared}
The number of labels in the last test can be reduced to
$2n+r+2$, and the rank to $2r+1$.
\end{corollary}

\begin{proof}
Fix a label $o$ and identify $x_o=y_o$. Take $|Z|=r-1$.
Replace condition (a) by the requirements that $X$ and $Y$ are
copies of $M$ and that $X\cup Y$ and $A$ both have rank $2r-1$.
Keep (b), interpreting parallelism as $r_{A/Z}(\{x_a,y_a\})=1$ also when the two labels coincide. For existence in the field case start with the model
above on a basis containing $o$, quotient by the single vector
$(v_o,-v_o)$, name the resulting equal columns only once, and
keep the remaining $r-1$ difference vectors for $Z$. The quotient
map is injective on each pure summand, as $v_o\ne0$.
The quotient by all differences has the required effect.

In a square of the new $A$, the mixed labels $x_a y_b$ are still
all distinct. The only label common to the two alphabets is $o$,
so the multiset of size two determines its two factors uniquely.
For a basis $I$ of $M$ containing $o$, the set $X_I\cup Y_I$
spans $A$ and has size $2r-1$. Thus its monomials are independent,
including the $r^2$ mixed labels. This gives exactly the tensor
product used in Lemma~\ref{R:identify}. The comparison after
contraction of $Z$ is unchanged. The four additional points in
Proposition~\ref{R:wings} can be attached at $o$. Counting the
$2n-1$ labels of the two copies, $r-1$ labels of $Z$ and four new
points proves both bounds and completes
Theorem~\ref{F:shared}.
\end{proof}

\begin{example}
For $r=3$ the shared test has $2n+5$ labels and rank seven. For
a nine-point input the diamond criterion has $45$ labels and
the shared test has $23$. This compares the sizes of the ground sets. It gives no
estimate on the smallest rejecting degree.

For a concrete example, take $M=\mathrm{PG}(2,p)$ and $o=[1:0:0]$.
Use coordinates indexed from $1$ to $7$. For a point with
representative $(a,b,c)$ take
\[
          (a,b,c,0,0,0,0),\qquad (a,0,0,b,c,0,0)
\]
as the two copies, with the common column for $o$ counted once.
Use the differences $e_2-e_4,e_3-e_5$ for $Z$, and the four
columns $e_6,e_6+e_1,e_7,e_7+e_1$ for the triangles.
Quotienting by $Z$ identifies the copies. In the ordinary square
of the first five coordinates, the mixed products have rank
nine. They are spanned by the nine distinct pair monomials
obtained by taking one basis element of each copy. After
contracting all products with a letter in $Z$ their rank drops
to six, the dimension of the quadratic forms in three variables.
For $p=2,3,5$ the input has $7,13,31$ points, respectively, and
the full extension has $19,31,67$ labels.
\end{example}

\subsection{A product with one three-point line}

\begin{conjecture}\label{R:single}
If some $A\in\TT(M,\Delta)$ belongs to $\RU$, then $M$ is
representable over a field.
\end{conjecture}

\begin{theorem}[The rank gap]\label{R:gap}
Under the hypothesis of Conjecture~\ref{R:single}, every minor
$N$ of $M$ of rank at most $r(M)-2$ is representable over a
field. If $N$ is a minor obtained by contracting $C$ and deleting
other elements, the rank gap holds in particular if $C$ contains two independent elements.
\end{theorem}

\begin{proof}
Remove loops of both $M$ and $N$ and assume $N$ has positive rank. Write
$N=(M/C)|S$. Take a basis $I$ of $C$, extend by a basis $J$ of
$N$, and complete $I\cup J$ to a basis of $M$ using $L$.
Put $W=I\cup L$. The set $L$ is independent over $C\cup S$.
Hence $(M/W)|S=N$, and $|W|=r(M)-r(N)\ge2$.
Here $A$ denotes the product in the conjecture. In $A$ the restriction to $W\times E(\Delta)$ is a direct
sum of $|W|$ triangles by the box ranks. Let $F$ be its closure.
Contracting $W\times E(\Delta)$ gives a product with first
factor $M/W$, by Lemma~\ref{C:basic}. Since $N$ is
loopless the labels of $S\times E(\Delta)$ lie outside $F$.
Hence contraction of $F$ preserves this same restriction,
a product of $N$ with $\Delta$.

Use the two-layer flag $F\subset E(A)$ and
Corollary~\ref{R:flagminor}, retaining two of the triangles from
the first layer and the product in the second. We obtain
$A'\oplus\Delta\oplus\Delta\in\RU$ for some
$A'\in\TT(N,\Delta)$. Theorem~\ref{R:common} represents a square
of $A'$ over a division ring. Apply Corollary~\ref{lem:collapse} to
each component of $N$ using restriction of the square to the
corresponding product. Combine the component fields as in
Lemma~\ref{R:identify}.
\end{proof}

\begin{corollary}\label{R:smallminor}
A counterexample $M$ to Conjecture~\ref{R:single} cannot contain
a non-field-representable minor of rank less than $r(M)-1$.
A minor-minimal counterexample would itself be an excluded minor
for representability over some field.
\end{corollary}

\begin{proof}
The first assertion is Theorem~\ref{R:gap}. For the second,
the hypothesis descends to every minor by
Lemmas~\ref{C:basic} and \ref{lem:symminor}. Minimality
therefore makes every proper minor field-representable.
\end{proof}

This argument leaves open the obstruction from rank-preserving
deletions. The next condition also treats some rank-one drops.

\begin{proposition}[An outside secant]\label{R:secant}
Suppose $A\in\TT(M,\Delta)$ belongs to $\RU$.
Let $M'$ be any minor of $M$ and let $N=M'|S$. Suppose $M'$
has a triangle $\{u,v,w\}$ with $u\in S$ and
$v,w\notin\cl_{M'}(S)$. Then $N$ is field-representable.
\end{proposition}

\begin{proof}
By taking minors of the product we can replace $M$ by $M'$.
Write $x,y$ for two of the three points in the second factor.
The restriction $A_S$ on $S\times E(\Delta)$ has rank $2r(N)$.
The two labels $(v,x),(v,y)$ increase its rank by two, by the
box formula on $(S\cup\{v\})\times\{x,y\}$, since the first
two columns span the third. The triangles on the copies of $\{u,v,w\}$ over $x,y$
therefore meet the hypotheses of
Proposition~\ref{R:wings}. The resulting division-ring representation
of a square of $A_S$ gives the conclusion by
Corollary~\ref{lem:collapse}, component by component, as before.
\end{proof}

The independent roles of the ingredients of
Theorem~\ref{F:shared} are now visible. Two attached triangles
give grid products and hence coordinates over a division ring.
The labelled identification by contraction then forces the two
commuting systems of coefficients to coincide. In the single-line
problem the product already supplies the identification, but
the two independent directions needed to represent its square
are available here only under additional hypotheses.

The unrestricted question asks whether $M\in\RU$ already implies
field representability. It is the ordinary special case motivated
by \cite[Theorem~1.4 and Remark~3.18]{Anderson}. Any negative
answer to Conjecture~\ref{R:single} would also give a negative
answer to that question by restricting to a single column.
Neither the contraction criterion nor the two attached triangles
give such an answer.

\section{Finite checks and further questions}\label{sec:checks}

\subsection{Finite checks with exact arithmetic}

The supplementary programs reproduce the following checks on
finite instances of the proofs. They use set operations and binary
elimination. The general bounds above hold for abstract products,
independently of the finite checks.

\paragraph{The plane obstruction.}
Example~\ref{C:ten} has $\binom{10}{3}-9=111$ bases. Direct
enumeration gives $25\,872$ ordered triples $(B,C,b)$ with $B,C$
bases and $b\in B-C$, each satisfying the exchange test. Of
the $27$ original lines, $183$ unordered pairs are disjoint.
One round adding intersections for all originally disjoint pairs
therefore leaves $193$ points. Including the new two-point lines,
there are $15\,312$ lines, and every pair of points belongs to
exactly one. This round concerns intersections only, before any
thickening. The three labels $p_3,q_3,y$ still form a basis.

\paragraph{The flat inequalities.}
One check enumerates all binary column lists of rank two through
four consisting of the identity and an increasing subset of the
other nonzero vectors, with no coloop and at most eight columns.
For each ground-set subset one can test \eqref{C:layer} by listing
every avoiding basis and its splits. Independently one can test
\eqref{C:flatcriterion} by listing all flats. On the $520$ lists
the two tests agree on all $105\,144$ subsets. These counts are
for normalized lists, without quotienting by isomorphism. In
rank four there is one list with $\Cdepth=4$, the five-point
circuit, and $506$ lists with $\Cdepth=2$. The checks also give
the formula of Proposition~\ref{C:uniform} in all thirty cases
$2\le r\le6$, $r+1\le r+d\le10$, and the values
$2,3,2,3,3$ for the first five books.

\paragraph{The planar construction.}
For $t=1,\ldots,120$ and fifteen further layer counts through
$512$, assign every used unit-grid vertex explicitly to its
branch set. Check that the sets are disjoint, each is connected,
every required edge is present and the resulting graph has
$4t+4$ vertices and $10t+4$ edges. The coordinate tests use
$257\,509$ grid vertices in total. They include changes of
strip number and incompletely filled final strips. A separate
walk enumeration for $2\le s\le40$ checks the $111\,930$
triangles for simultaneous use of both directions of a crossing.

\paragraph{Binary quotient check.}
For $2\le r,s\le6$ take both the binary circuit $U_{r,r+1}$
and the entire binary projective geometry of rank $r$, using
singleton groups in both. Form the incidence product on the
assembled graph. In each of the fifty instances the contracted
positions are independent and the retained basis spokes increase
their rank by exactly $sr$. For every retained nonspoke pair
$z_{ij}$ the binary sum $z_{ij}+z_{0i}+z_{0j}$ reduces to zero
modulo the contracted columns. Across these cases there are
$19\,600$ contracted and $7\,920$ retained positions. The check
includes every nonbasis label. The abstract result for arbitrary
products comes from the rank and walk arguments of
Section~\ref{C:upper}.

For grouped layers we also take all nonzero binary vectors in
ranks $4$ through $7$, and $s=3,\ldots,6$. Split a coordinate
basis into groups of size $\lfloor r/2\rfloor$ and a possible
remainder. For each group take $L$ to be the complementary
coordinates and $R$ to consist of the sums of each group vector
with a distinct member of $L$. This satisfies \eqref{C:layer}.
The sixteen resulting instances give the same quotient equalities
on $12\,272$ retained positions after $7\,548$ independent
contractions.

\paragraph{Pappus obstructions, characteristic records, and two-copy models.}
The incidence script \texttt{anc/C/incidence.py} verifies the
specialization of \cite[Theorem~7.9, (7.24)]{BGL} in
Remark~\ref{C:bgl} (yielding $(43,42)$), checks all eight Pappus
failure configurations of Corollary~\ref{C:eight} (with basis counts
$76,75,75,74,75,74,74,73$) for the square-spanning deductions of
Lemma~\ref{C:pappus} and their index-permutation symmetries, and
verifies the homogeneous cross-product characteristic records of
Lemma~\ref{C:prime} across all $64$ ordered pairs of primes
$(p,q)$ among the first eight primes $\{2,3,5,7,11,13,17,19\}$.
The script \texttt{anc/C/extension\_checks.py} checks the concrete
shared-point two-copy models for $\mathrm{PG}(2,p)$ ($p\in\{2,3,5\}$,
enlarged ground-set sizes $19,31,67$), exhaustively verifying rank
preservation on all $63$, $377$, and $4\,991$ subsets of size at most
three, square ranks $28$ and $15$, mixed rank $9$, and post-contraction
quotient rank $6$. All four scripts are executed and SHA-256 verified
by \texttt{python3 anc/run.py}.

\subsection{Further questions}

Theorem~\ref{C:main} fixes the smallest possible uniform treewidth.
It leaves open which families of that width can test skew
representability. Theorem~\ref{C:cores} answers this for iterated
triangle attachments to a fixed graph. One can ask whether a
testing family of width three must contain, as graph minors,
arbitrarily deep triangle expansions of some fixed nontrivial
core. The operation supplying one-point extensions in
Theorem~\ref{C:edge} uses an entire round of fresh triangles.

The grid bound raises a separate question for an individual
input. For simple connected $M$ of rank at least two and
$s\ge4$, how small can $k(M,s)$ be in terms of
$\Cdepth(M)$? Proposition~\ref{C:spare} rules out a uniform
converse to Theorem~\ref{C:route} without connectedness.
In that example, one direct summand supplies a product for
another summand. Understanding whether connected
matroids permit a comparable transfer would clarify the role
of the flat inequalities in Theorem~\ref{C:flat}.

Next, Theorem~\ref{C:relativewidth} determines only the order
of growth of the least uniform width for implications with
targets of bounded rank. The construction increases rank by
coupling copies along a chosen input point. The lower bound
uses branch decompositions and only a single clique as target.
Closing the gap between these two estimates remains a quantitative
problem even with a triangle as input.

Finally, two further open questions emerge from the symmetric-square and
ordinary-power field criteria. First, by
Proposition~\ref{C:forestfield}, the square-constrained graphic test
at treewidth one (all forests) is equivalent to the conjunction of an
ordinary symmetric square of $M$ and the nonemptiness of $\TT(M,M)$;
it remains open whether these two conditions alone already force
field representability, even on connected inputs. Second,
Conjecture~\ref{R:single} asks whether admitting all ordinary
symmetric powers for a single product $A\in\TT(M,\Delta)$ implies
field representability of $M$, bridging our rank-gap theorem
(Theorem~\ref{R:gap}) toward the unrestricted question of whether
$M\in\RU$ implies field representability.

\section*{Provenance and use of AI}
OpenAI Codex (GPT-6.3) contributed substantially to developing the
constructions and mathematical arguments, drafting and editing the
text and proofs, conducting literature searches, and writing and
running the finite verification programs. There has been no
independent human peer review or new formal proof. Run
\texttt{python3 anc/run.py} in the extracted source directory to
reproduce all finite checks. Their scope is limited to the concrete
examples, configurations, and finite certificates tested and does not
mechanically validate every general proof.

\end{document}